\documentclass[11pt]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{xurl}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\crk}{crk}
\DeclareMathOperator{\ncrk}{ncrk}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\row}{row}
\DeclareMathOperator{\Alt}{Alt}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\GL}{GL}

\title[Krylov Reductions and Dimension-Four/Five Non-Commutative Rank Bounds]{Krylov Reductions, an Upper Bound Below $8/5$ for $4$-Dimensional\\
Matrix Spaces, Bilinear Syzygies, and Dimension-Five\\
Non-Commutative Rank Bounds}

\author{Tejasvi Singh Tomar}

\date{December 2026}

\begin{document}

\begin{abstract}
We study the dimension-dependent ratio $\alpha_F(m) :=\allowbreak \sup_{\dim_F(L) \le m} \ncrk(L)/\crk(L)$ and the small-rank maxima $M_{F,m}(r) :=\allowbreak \max\{\ncrk(L) : \dim_F(L) \le m,\allowbreak\, \crk(L) = r\}$ for linear matrix spaces $L$ over an arbitrary field $F$. Decomposing a $4$-dimensional space $L_{\overline{F}}$ around a maximal-rank element $A = \diag(I_r, 0)$ into blocks $\bigl(\begin{smallmatrix} P & Q \\ R & 0 \end{smallmatrix}\bigr)$, we iterate a Kronecker canonical form reduction on an auxiliary stacked pencil preserving an invariant Krylov subspace inside $Q$, and then apply the same reduction to the residual lower-right block of $R^T$. Combined with the residual compression bounds that follow from $R P Q \equiv 0$, this two-stage reduction proves $\alpha_F(4) \le \frac{259}{162} < \frac{8}{5}$ over every field $F$ (giving $M_{F,4}(5 t) \le 8 t - 1$ for all $t \ge 1$) and gives the exact values $M_{F,4}(r) = \lfloor \frac{3}{2} r \rfloor$ for every $0 \le r \le 10$ and for $r = 12$. We also establish a bilinear syzygy lemma showing that $M_{F,4}(r) < \lfloor \frac{8}{5} r \rfloor$ for three more infinite families of ranks, including $M_{F,4}(5 t + 2) \le 8 t + 2$ for every $t \ge 1$. Finally, we prove that $\dim Q \le 2$ or $\dim R \le 2$ implies $\ncrk(L) \le \frac{3}{2} r$, establish a linear upper bound on the column span $d^{\mathrm{col}}(L)$ whenever $\ncrk(L) > \frac{3}{2} r$, and apply it with the residual compression inequality in dimension $5$ to obtain $\alpha_F(5) \le \frac{6385}{3564} < \frac{9}{5}$ and $\alpha_F(m) \le 2 - \frac{743}{3564 \cdot 2^{m - 5}}$ for every $m \ge 5$.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Deciding the maximum rank of a linear space of matrices---Edmonds' problem---and comparing it with the inner (non-commutative) rank over the free skew field are central questions in linear algebra and algebraic complexity~\cite{FR04,DM18}. By the characterization of Fortin and Reutenauer~\cite{FR04}, the non-commutative rank equals the minimal compression size of the matrix space, so the ratio between non-commutative and commutative rank measures the worst-case gap between skew-field rank and generic commutative rank. While every $1$- or $2$-dimensional matrix space has equal commutative and non-commutative rank by Kronecker's theory of matrix pencils~\cite{Gan59}, nontrivial gaps appear starting in dimension $3$ and govern the growth of the worst-case ratio toward the asymptotic factor $2$~\cite{Fla62,DM18,Tom26c}. Understanding the low-dimensional regime $m = 4, 5$ is therefore a natural step toward determining the exact dimension-dependent transition from ratio $1$ to $2$.

Throughout this paper, $F$ denotes an arbitrary field with algebraic closure $\overline{F}$. For a linear subspace $L \subseteq \Mat_{c \times b}(F)$, its \emph{commutative rank} $\crk(L)$ is the rank of a generic element of $L \otimes_F F(x_1, \dots, x_m)$ (equivalently, the maximum rank of a matrix in $L_{\overline{F}} := L \otimes_F \overline{F}$), and its \emph{non-commutative rank} $\ncrk(L) := \ncrk_{\overline{F}}(L)$ is the minimum sum $p + q$ of a $(p, q)$-compression of $L_{\overline{F}}$, i.e., a $(c - p) \times (b - q)$ zero block in adapted bases of $\overline{F}^c$ and $\overline{F}^b$~\cite{FR04}. By Fortin and Reutenauer~\cite[Theorem~1]{FR04} and~\cite[Lemma~2.1]{Tom26c}, minimal compression size is invariant under arbitrary field extensions, so $\ncrk_F(L) = \ncrk(L)$ over every field $F$. We also write
\[
  d^{\mathrm{col}}(X) := \dim_{\overline{F}} \mathrm{span}\{\im(Y) : Y \in X\}, \qquad
  d^{\mathrm{row}}(X) := \dim_{\overline{F}} \mathrm{span}\{\row(Y) : Y \in X\}
\]
for any linear subspace $X \subseteq \Mat_{c \times b}(\overline{F})$ (and abbreviate $d_Q := d^{\mathrm{col}}(Q)$, $d_R := d^{\mathrm{row}}(R)$ when $Q, R$ are off-diagonal blocks inside $\overline{F}^r$).

Classically, $\crk(L) \le \ncrk(L) \le 2\crk(L) - 1$ for $\crk(L) \ge 1$~\cite{Fla62,FR04,DM18}, and the exterior spaces $X(p, 2p + 1)$ show that the factor $2$ is asymptotically sharp as the dimension grows~\cite{DM18}. For bounded dimension $m \ge 1$ and rank $r \ge 0$, set
\[
  \alpha_F(m) := \sup_{\substack{L \subseteq \Mat_{c \times b}(F) \\ \dim_F(L) \le m,\; \crk(L) > 0}} \frac{\ncrk(L)}{\crk(L)}, \qquad
  M_{F, m}(r) := \max_{\substack{L \subseteq \Mat_{c \times b}(F) \\ \dim_F(L) \le m,\; \crk(L) = r}} \ncrk(L),
\]
and write $M(r) := \max_{\crk(L) = r} \ncrk(L)$ for the unconstrained maximum. Earlier work established $\alpha_F(1) = \alpha_F(2) = 1$, exact $M_{F, 3}(r) = \lfloor \frac{3}{2} r \rfloor$ ($\alpha_F(3) = \frac{3}{2}$), and the $3$-dimensional column-span bound $d^{\mathrm{col}}(L) \le 3(2 r - \ncrk(L))$~\cite[Theorem~1.4]{Tom26c}, followed by $\alpha_F(4) \le \frac{160}{97} \approx 1.6495$, exact $M_{F, 4}(r) = \lfloor \frac{3}{2} r \rfloor$ for $0 \le r \le 8$, Rank-$4$ Rigidity ($d_Q = d_Q^{\mathrm{row}} = 6$ when $\crk(Q) = 4$ and $\ncrk(Q) = 6$), and exact unconstrained maxima $M(9) = 14$ and $M(10) = 16$~\cite[Theorems~1.1--1.2]{Tom26d}. For every $m \ge 5$, the upper bound on $\alpha_F(m)$ in~\cite{Tom26c,Tom26d} was obtained solely by iterating the step $\alpha_{\overline{F}}(m) \le 1 + \frac{1}{2}\alpha_{\overline{F}}(m - 1)$ from $m = 4$.

In this paper, we replace the case analysis of~\cite{Tom26d}, which runs over Kronecker canonical forms (KCF) of fixed degree, with a two-stage Krylov reduction. The first stage alone lowers the upper bound on $\alpha_F(4)$ from $\frac{160}{97}$ to $\frac{8}{5}$. With the second stage we prove $\alpha_F(4) \le \frac{259}{162}$ and obtain a bilinear syzygy lemma (Proposition~\ref{prop:bilinear-syzygy}) and the exact values of $M_{F, 4}(r)$ listed in Theorem~\ref{thm:alpha4-below-8-5}(2). The same stage also gives a $4$-dimensional analogue of the column-span bound of~\cite{Tom26c} and an improved upper bound on $\alpha_F(m)$ for every $m \ge 5$.

\subsection{Main results}

Our first theorem brings the upper bound on $\alpha_F(4)$ below $\frac{8}{5}$ and extends the table of exact values of $M_{F, 4}(r)$ through $r = 10$ and to $r = 12$.

\begin{theorem}\label{thm:alpha4-below-8-5}
Let $F$ be any field.
\begin{enumerate}[label=(\arabic*)]
  \item Every linear subspace $L \subseteq \Mat_{c \times b}(F)$ with $\dim_F(L) \le 4$ and $r := \crk(L) \ge 0$ satisfies
  \[
    \ncrk_F(L) = \ncrk(L) \le \frac{259}{162}\, r.
  \]
  Consequently, $\frac{3}{2} \le \alpha_F(4) \le \frac{259}{162} < \frac{8}{5}$, and $M_{F, 4}(5 t) \le 8 t - 1$ for every integer $t \ge 1$.
  \item For every integer $r \in \{0, 1, \dots, 10\} \cup \{12\}$,
  \[
    M_{F, 4}(r) = \left\lfloor \frac{3}{2}\, r \right\rfloor \qquad \bigl(\text{values } 0, 1, 3, 4, 6, 7, 9, 10, 12, 13, 15 \text{ and } M_{F, 4}(12) = 18\bigr).
  \]
  In particular, $M_{F, 4}(r) < M(r)$ at every $r \in \{6, 7, 8, 9, 10, 12\}$, with $M_{F, 4}(12) = 18 \le M(12) - 2$.
\end{enumerate}
\end{theorem}

Here $\frac{259}{162} \approx 1.5988$. Our second theorem uses Proposition~\ref{prop:bilinear-syzygy} to show $M_{F, 4}(r) < \lfloor \frac{8}{5} r \rfloor$ for three more families of ranks, sharpening Theorem~\ref{thm:alpha4-below-8-5}(1) at small ranks (including $M_{F, 4}(17) \le 26$, $M_{F, 4}(22) \le 34$, $M_{F, 4}(24) \le 37$, and $M_{F, 4}(49) \le 77$).

\begin{theorem}\label{thm:syzygy-families}
Let $F$ be any field.
\begin{enumerate}[label=(\arabic*)]
  \item For every integer $t \ge 1$, $M_{F, 4}(5 t + 2) \le 8 t + 2 = \lfloor \frac{8}{5}(5 t + 2) \rfloor - 1$.
  \item For every integer $u \ge 2$, $M_{F, 4}(10 u + 4) \le 16 u + 5 = \lfloor \frac{8}{5}(10 u + 4) \rfloor - 1$.
  \item For every integer $u \ge 4$, $M_{F, 4}(10 u + 9) \le 16 u + 13 = \lfloor \frac{8}{5}(10 u + 9) \rfloor - 1$.
\end{enumerate}
\end{theorem}

Our third theorem shows that the $\frac{3}{2}$ bound holds whenever an off-diagonal block has dimension at most $2$, and establishes a column-span bound for $4$-dimensional spaces analogous to the $3$-dimensional bound $d^{\mathrm{col}}(L) \le 3(2 r - \ncrk(L))$ of~\cite[Theorem~1.4(3)]{Tom26c}.

\begin{theorem}\label{thm:4d-span}
Let $L \subseteq \Mat_{c \times b}(\overline{F})$ be a linear subspace with $\dim_{\overline{F}}(L) \le 4$, $r := \crk(L) \ge 1$, and $N := \ncrk(L) - r$.
\begin{enumerate}[label=(\arabic*)]
  \item Decomposing $L$ around a rank-$r$ element $A = \diag(I_r, 0)$ as $B = \bigl(\begin{smallmatrix} P(B) & Q(B) \\ R(B) & 0 \end{smallmatrix}\bigr)$ (where $Q$ or $R$ is empty if $b = r$ or $c = r$), if $\dim_{\overline{F}} Q(L) \le 2$ or $\dim_{\overline{F}} R(L) \le 2$, then $\ncrk(L) \le \frac{3}{2}\, r$, i.e., $N \le \frac{1}{2}\, r$.
  \item Whenever $N > \frac{1}{2}\, r$, we have
  \[
    99\, d^{\mathrm{col}}(L) + 1782\, N \le 1237\, r \qquad \text{and} \qquad 99\, d^{\mathrm{row}}(L) + 1782\, N \le 1237\, r.
  \]
  In particular, at $N = \frac{97}{162}\, r$, we have $d^{\mathrm{col}}(L) \le \frac{170}{99}\, r$.
\end{enumerate}
\end{theorem}

Because the coefficient $\frac{170}{99}$ at $N = \frac{97}{162}\, r$ is less than $2$, Theorem~\ref{thm:4d-span} and the residual compression inequality of Lemma~\ref{lem:m-comp-gen} yield an improved upper bound on $\alpha_F(5)$---well below both $\frac{9}{5}$ and the induction step $1 + \frac{1}{2} \cdot \frac{259}{162} = \frac{583}{324}$---and hence improve $\alpha_F(m)$ at every dimension $m \ge 5$.

\begin{theorem}\label{thm:alpha5}
Let $F$ be any field.
\begin{enumerate}[label=(\arabic*)]
  \item Every linear subspace $L \subseteq \Mat_{c \times b}(F)$ with $\dim_F(L) \le 5$ and $r := \crk(L) \ge 0$ satisfies
  \[
    \ncrk_F(L) = \ncrk(L) \le \frac{6385}{3564}\, r.
  \]
  Consequently, $\frac{5}{3} \le \alpha_F(5) \le \frac{6385}{3564} < \frac{9}{5}$, and for every integer $m \ge 5$,
  \[
    2 - \frac{1}{\lceil m/2 \rceil} \le \alpha_F(m) \le 2 - \frac{743}{3564 \cdot 2^{m - 5}}.
  \]
  \item In particular, $M_{F, 5}(15) \le 26$, $M_{F, 5}(20) \le 35$, $M_{F, 5}(25) \le 44$, and $M_{F, 5}(30) \le 53$.
\end{enumerate}
\end{theorem}

Here $\frac{6385}{3564} \approx 1.7915$ and $\frac{743}{3564} \approx 0.2085 > \frac{1}{5}$. The bounds in Theorem~\ref{thm:alpha5}(2) improve on the values $27, 36, 45, 54$ given by $\lfloor \frac{9}{5} r \rfloor$; at $r = 10$ the floor $17$ is also smaller than $\lfloor \frac{9}{5} \cdot 10 \rfloor = 18$, though~\cite[Theorem~1.2(2)]{Tom26d} already gives the sharper unconstrained value $M(10) = 16$. Over fields of characteristic zero, Tyagi~\cite{Tya26} shows $\ncrk(L) \le \frac{2s}{s + 1}\crk(L)$ for every matrix space $L$ of dimension $s$, which gives $\alpha_F(5) = \frac{5}{3}$ and improves Theorem~\ref{thm:alpha5}(1) for every $m \ge 5$ in that case; at $m = 4$ it gives $\frac{8}{5}$, so Theorem~\ref{thm:alpha4-below-8-5}(1) remains the best known bound there.

\emph{Proof overview.} For a $4$-dimensional space $L$ decomposed around a rank-$r$ matrix $A = \diag(I_r, 0)$ into blocks $\bigl(\begin{smallmatrix} P & Q \\ R & 0 \end{smallmatrix}\bigr)$, we put $Q$ into block form around a maximal-rank element and track the smallest invariant subspace of its top-left block containing the image of its top-right block $Q_Q$. Starting from the bottom-left block of $Q$, we repeatedly place an auxiliary $2$-dimensional stacked pencil into Kronecker canonical form over $\overline{F}$ and move the columns of its regular and left-singular blocks into a growing compressed set while keeping this Krylov subspace supported on the remaining columns. At termination, only right-singular blocks and zero columns remain, producing a block lower-triangular compression of $Q$ whose excess is controlled by $\crk(Q_Q)$. Combined with the residual bound that follows from $R P Q \equiv 0$, this compression eliminates $\crk(Q_Q)$ and already gives $\alpha_F(4) \le \frac{8}{5}$. Comparing coefficients of the defining variable in $R Q \equiv 0$ further confines the leading block of $R$ to at most as many nonzero rows as the rank of the terminal pencil, leaving a residual lower-right block of $R$ of dimension at most $3$.

To go below $\frac{8}{5}$, we apply the same Krylov reduction a second time to the transpose of that residual lower-right block of $R$, splitting $\overline{F}^r$ into three coordinate blocks and confining the corresponding block of $Q$ to at most as many columns as the second terminal pencil's rank. In the one-stage bound $\frac{8}{5}$, equality is only approached when both terminal blocks leave large zero-column and off-diagonal blocks unconstrained; the second stage couples those two blocks inside a pair of nested off-diagonal residual submatrices whose row and column spans are bounded by~\cite[Theorem~1.4(3)]{Tom26c}, forcing a strictly tighter trade-off. Taking a nonnegative integer combination of $17$ inequalities eliminates all $15$ auxiliary parameters and gives $162\, N \le 97\, r$, proving Theorem~\ref{thm:alpha4-below-8-5}(1). When both terminal linear kernels attain full rank, monic polynomial division over $\overline{F}[t, x, y]$ decomposes the central block of $P$ into constant multiples of those kernels (Proposition~\ref{prop:bilinear-syzygy}), which implies Theorem~\ref{thm:syzygy-families} and settles $M_{F, 4}(10) = 15$ and $M_{F, 4}(12) = 18$. A separate Krylov analysis at $r = 9$ then completes the proof of Theorem~\ref{thm:alpha4-below-8-5}(2). For Theorem~\ref{thm:4d-span}, inspecting the linear coefficient of $R Q \equiv 0$ on the image of $Q$ rules out off-diagonal blocks of dimension at most $2$ when $N > \frac{1}{2} r$, and a nonnegative integer combination of $16$ inequalities from the two-stage decomposition gives $99\, d^{\mathrm{col}}(L) + 1782\, N \le 1237\, r$. Finally, Theorem~\ref{thm:alpha5} follows by extending the residual compression inequality to arbitrary dimension $m$ and applying Theorem~\ref{thm:4d-span}(2) to $Q$, $R^T$, and the two $4$-dimensional residual matrices at $(d_Q, 0)$ and $(0, d_R)$.

\emph{Organization.} Section~\ref{sec:krylov} establishes Lemma~\ref{lem:m-comp-gen} (the residual compression inequality in arbitrary dimension), Theorem~\ref{thm:4d-span}(1), the Terminal Krylov Stacked-Pencil Lemma (Lemma~\ref{lem:krylov}), and the second-stage block decomposition (Lemma~\ref{lem:second-stage}). Section~\ref{sec:alpha4} proves Theorem~\ref{thm:alpha4-below-8-5}(1), Proposition~\ref{prop:bilinear-syzygy}, Theorem~\ref{thm:syzygy-families}, and Theorem~\ref{thm:alpha4-below-8-5}(2), and summarizes the small-rank bounds in Table~\ref{tab:small-m4}. Section~\ref{sec:span-dim5} proves Theorem~\ref{thm:4d-span}(2) and Theorem~\ref{thm:alpha5}, and closes with open questions. All proofs are purely algebraic and do not rely on computation; an ancillary Python script accompanying the archival package independently checks the integer identities, Krylov reductions, bilinear syzygies, and finite-field test cases.

\section{Residual Compression and Two-Stage Krylov Reduction}\label{sec:krylov}

We fix three conventions for the rest of the paper. First, whenever a matrix space $L \subseteq \Mat_{c \times b}(\overline{F})$ of commutative rank $r$ is decomposed around a rank-$r$ element $A = \diag(I_r, 0)$ as $B = \bigl(\begin{smallmatrix} P(B) & Q(B) \\ R(B) & 0 \end{smallmatrix}\bigr)$, we call a left/right basis change on $\overline{F}^c \times \overline{F}^b$ \emph{admissible} if it preserves $A = \diag(I_r, 0)$: that is, a conjugation on $\{1, \dots, r\}$ together with independent row operations on $\{r + 1, \dots, c\}$ and column operations on $\{r + 1, \dots, b\}$. Every admissible basis change preserves the identities $R P^k Q \equiv 0$ ($k \ge 0$) of~\cite[Lemma~3.1(1)]{Tom26c}, and every basis change used below is admissible unless noted otherwise. Second, we allow the off-diagonal blocks $Q$ or $R$ to be empty when $b = r$ or $c = r$, and similarly allow the top-right subblock $Q_Q$ of $Q$ (resp.\ $R_R$ of $R^T$) to have $0$ columns when $r_Q = b - r$ (resp.\ $r_R = c - r$), setting $r_{Q_Q} := 0$ (resp.\ $r_{R_R} := 0$) in that case; the upper bounds $N \le r_Q + r_{Q_Q}$ and $N \le r_R + r_{R_R}$ then follow from $N \le \ncrk(Q) \le b - r = r_Q$ and $N \le \ncrk(R) \le c - r = r_R$. Third, whenever a bound is applied with a lower bound $\ncrk(X) \ge N - x$, the case $N - x \le 0$ is allowed, since $\ncrk(X) \ge 0$.

We first record that the residual compression bound of~\cite[Lemma~2.1]{Tom26d} holds, with the same proof, in every dimension $m \ge 3$.

\begin{lemma}\label{lem:m-comp-gen}
Let $m \ge 3$ be an integer, and let $L \subseteq \Mat_{c \times b}(\overline{F})$ satisfy $\dim_{\overline{F}}(L) \le m$, $r := \crk(L) \ge 1$, $b, c > r$, and $N := \ncrk(L) - r \ge 1$. Write $B = \bigl(\begin{smallmatrix} P(B) & Q(B) \\ R(B) & 0 \end{smallmatrix}\bigr)$ relative to $A = \diag(I_r, 0) \in L$, with $r_Q := \crk(Q)$ and $r_R := \crk(R)$. For any $(p_Q, q_Q)$-compression of $Q(L)$ with $0 \le p_Q \le r$ and $0 \le q_Q \le b - r$, apply an admissible basis change on $\{1, \dots, r\}$ and $\overline{F}^{b - r}$ so that $Q = \bigl(\begin{smallmatrix} Q_{11} & Q_{12} \\ Q_{21} & 0 \end{smallmatrix}\bigr)$ ($p_Q$ and $r - p_Q$ rows; $q_Q$ and $b - r - q_Q$ columns), $P = \bigl(\begin{smallmatrix} P_{11} & P_{12} \\ P_{21} & P_{22} \end{smallmatrix}\bigr)$, and $R = (R_1 \mid R_2)$. Then the residual submatrix $\mathcal{M}(B) := \bigl(\begin{smallmatrix} P_{21}(B) & Q_{21}(B) \\ R_1(B) & 0 \end{smallmatrix}\bigr)$ satisfies $\dim_{\overline{F}} \mathcal{M}(L) \le m - 1$, $\ncrk(\mathcal{M}) \ge N$, $d^{\mathrm{row}}(\mathcal{M}) \ge d_R + p_Q - r$, and
\[
  \crk(\mathcal{M}) \le r - r_R - 2 r_Q + p_Q + 2 q_Q.
\]
Consequently,
\[
  N \le \alpha_{\overline{F}}(m - 1)\,\bigl(r - r_R - 2 r_Q + p_Q + 2 q_Q\bigr),
\]
and symmetrically for any $(p_R, q_R)$-compression of $R(L)$ with $0 \le p_R \le c - r$ and $0 \le q_R \le r$,
\[
  N \le \alpha_{\overline{F}}(m - 1)\,\bigl(r - r_Q - 2 r_R + q_R + 2 p_R\bigr).
\]
\end{lemma}

\begin{proof}
Every step in the proof of~\cite[Lemma~2.1]{Tom26d} up to the bound $\crk(\mathcal{M}) \le r - r_R + \rank(R_1) - \rank(Q_{12}) \le r - r_R - 2 r_Q + p_Q + 2 q_Q$ uses only $A = \diag(I_r, 0)$, $R Q \equiv 0$, $R P Q \equiv 0$, and $\mathcal{M}(A) = 0$ (which implies $\dim_{\overline{F}} \mathcal{M}(L) \le \dim_{\overline{F}}(L) - 1 \le m - 1$), without any restriction on $m$. Because $\ncrk(\mathcal{M}) \ge N \ge 1$, we have $\crk(\mathcal{M}) \ge 1$; the bound $\ncrk(\mathcal{M}) \le \alpha_{\overline{F}}(m - 1)\,\crk(\mathcal{M})$ proves the first inequality, and transposing $L$ proves the second.
\end{proof}

We next prove Theorem~\ref{thm:4d-span}(1), which sharpens, for $4$-dimensional spaces with $\dim Q(L) \le 2$ or $\dim R(L) \le 2$, the bound on $N$ from $\frac{3}{5} r$ to $\frac{1}{2} r$.

\begin{proof}[Proof of Theorem~\ref{thm:4d-span}(1)]
If $\dim_{\overline{F}}(L) \le 3$, then $N \le \frac{1}{2} r$ by~\cite[Theorem~1.4(2)]{Tom26c}; if $b \le r$ or $c \le r$, then $N \le 0$. Assume $\dim_{\overline{F}}(L) = 4$ and $b, c > r$. By transposing $L$ if needed, assume $\dim_{\overline{F}} Q(L) \le 2$.

If $r_Q = 0$, then $Q \equiv 0$ and $N \le \ncrk(Q) = 0$. Assume $r_Q \ge 1$. By~\cite[Theorem~1.4(1)]{Tom26c}, $\ncrk(Q) = r_Q$, so $N \le r_Q$. Since $Q(A) = 0$ and $\dim_{\overline{F}}(L/\langle A \rangle) = 3 > 2 \ge \dim_{\overline{F}} Q(L)$, there exists $B_0 \in L \setminus \langle A \rangle$ with $Q(B_0) = 0$. Extend $(A, B_0)$ to a basis $(A, B_0, B_1, B_2)$ of $L$ and write $B = s A + t B_0 + x B_1 + y B_2$. Then $Q = Q(x, y)$ has no $t$-term, whereas $R(t, x, y) = t R^{(t)} + R^{(x, y)}(x, y)$.

Put $V_Q := \mathrm{span}_{\overline{F}}\{\im Q(x, y)\} \subseteq \overline{F}^r$ and $d_Q := \dim_{\overline{F}} V_Q \le r$. Conjugate $\{1, \dots, r\}$ so that the first $d_Q$ basis vectors span $V_Q$, and write $Q = \binom{\widetilde{Q}(x, y)}{0}$ and $R = (\widetilde{R}(t, x, y) \mid R_5(t, x, y))$ into $d_Q$ and $r - d_Q$ columns. The $t^1$-coefficient of $R Q \equiv 0$ is $\widetilde{R}^{(t)} \widetilde{Q}(x, y) \equiv 0$. Since $\widetilde{R}^{(t)}$ is constant and $\mathrm{span}_{\overline{F}}\{\im \widetilde{Q}\} = \overline{F}^{d_Q}$, we obtain $\widetilde{R}^{(t)} = 0$ on every row of $R$. Hence $\widetilde{R} = \widetilde{R}^{(x, y)}(x, y)$ satisfies $\dim_{\overline{F}} \widetilde{R} \le 2$ and $\widetilde{R} \widetilde{Q} \equiv 0$ inside $\overline{F}^{d_Q}$. By~\cite[Theorem~1.4(1)]{Tom26c}, $\ncrk(\widetilde{R}) = \crk(\widetilde{R}) \le d_Q - r_Q$. Because $R$ is covered by the $r - d_Q$ columns of $R_5$ together with a minimal compression of $\widetilde{R}$, we get $N \le \ncrk(R) \le (r - d_Q) + (d_Q - r_Q) = r - r_Q$. Adding $N \le r_Q$ gives $2 N \le r$, i.e., $N \le \frac{1}{2} r$.
\end{proof}

Now let $L \subseteq \Mat_{c \times b}(\overline{F})$ satisfy $\dim_{\overline{F}}(L) = 4$, $r := \crk(L) \ge 1$, $b, c > r$, $N := \ncrk(L) - r \ge 1$, $\dim_{\overline{F}} Q(L) = \dim_{\overline{F}} R(L) = 3$, and $1 \le r_Q \le b - r$, $1 \le r_R \le c - r$. Pick $B_0 \in L$ with $\rank Q(B_0) = r_Q$, extend $(A, B_0)$ to a basis $(A, B_0, B_1, B_2)$ of $L$, and write $B = s A + t B_0 + x B_1 + y B_2$. By an admissible basis change on $\{1, \dots, r\}$ and $\overline{F}^{b - r}$, put $Q(1, 0, 0) = \diag(I_{r_Q}, 0)$ and
\[
  Q(t, x, y) = \begin{pmatrix} t I_{r_Q} + P_Q(x, y) & Q_Q(x, y) \\ R_Q(x, y) & 0 \end{pmatrix},
\]
with $r_{Q_Q} := \crk(Q_Q)$. Define the $P_Q$-invariant Krylov subspace
\[
  \mathcal{K} := \sum_{j = 0}^{\infty} \im_{\overline{F}(x, y)}\bigl(P_Q(x, y)^j Q_Q(x, y)\bigr) \subseteq \overline{F}(x, y)^{r_Q}.
\]
By~\cite[Lemma~3.1(1)]{Tom26c}, $R_Q(x, y) P_Q(x, y)^j Q_Q(x, y) \equiv 0$ for every $j \ge 0$, so $R_Q(x, y) v \equiv 0$ for every $v \in \mathcal{K}$, and $\dim_{\overline{F}(x, y)} \mathcal{K} \ge \dim_{\overline{F}(x, y)} \im(Q_Q) = r_{Q_Q}$.

\begin{lemma}[Terminal Krylov Stacked-Pencil Lemma]\label{lem:krylov}
Under the hypotheses above, there exist integers $s^* \in [0, r_Q]$ and $r_1^* \in [0, s^*]$, a $(p_Q^*, q_Q^*)$-compression of $Q(L)$ with
\[
  p_Q^* := s^* + r_1^* \le r, \qquad q_Q^* := r_Q - s^* \le r_Q \le b - r,
\]
and a $2$-dimensional pencil $M^*(x, y)$ on $s^*$ columns of rank $r_1^*$ consisting solely of right-singular Kronecker blocks $L_{\varepsilon_i}$ ($m_1^*$ blocks, $\varepsilon_i \ge 1$, of which $m_1^{(1)*}$ have $\varepsilon_i = 1$) and $z_0^*$ zero columns (with $s^* = r_1^* + m_1^* + z_0^*$), such that:
\begin{enumerate}[label=(\arabic*)]
  \item Via an admissible basis change on $\overline{F}^r = \overline{F}^{p_Q^*} \oplus \overline{F}^{r - p_Q^*}$ and $\overline{F}^{b - r}$, $Q(L)$ is block lower-triangular:
  \[
    Q(t, x, y) = \begin{pmatrix} Q_{11}(t, x, y) & Q_{12}(t, x, y) \\ Q_{21}(t, x, y) & 0 \end{pmatrix}, \qquad
    Q_{12}(t, x, y) = \begin{pmatrix} t I_{s^*} + P^*(x, y) & Q_Q^*(x, y) \\ \widetilde{R}_{\mathrm{right}}^*(x, y) \;\; 0_{r_1^* \times z_0^*} & 0 \end{pmatrix},
  \]
  where $\crk(Q_{12}) = s^*$, $\widetilde{R}_{\mathrm{right}}^* = \bigoplus_{i = 1}^{m_1^*} L_{\varepsilon_i}(x, y)$ has size $r_1^* \times (r_1^* + m_1^*)$, $Q_Q^*$ has homogeneous degree-$1$ entries with $\crk(Q_Q^*) = r_{Q_Q}$ and $\begin{pmatrix} \widetilde{R}_{\mathrm{right}}^* & 0_{r_1^* \times z_0^*} \end{pmatrix} Q_Q^* \equiv 0$, $Q_{12}$ occupies $p_Q^*$ rows, and $Q_{21}$ occupies $r - p_Q^*$ rows and $q_Q^*$ columns.
  \item We have
  \[
    N \le p_Q^* + q_Q^* = r_Q + r_1^*, \qquad
    p_Q^* + 2 q_Q^* = 2 r_Q - \dim_{\overline{F}(x, y)} \ker(M^*) \le 2 r_Q - \dim_{\overline{F}(x, y)}(\mathcal{K}) \le 2 r_Q - r_{Q_Q},
  \]
  where $\dim_{\overline{F}(x, y)} \ker(M^*) = s^* - r_1^* = m_1^* + z_0^*$, and moreover $r_{Q_Q} \le m_1^{(1)*} + z_0^*$. Parts~(1) and~(2) apply equally to any space $Q' \subseteq \Mat_{r' \times b'}(\overline{F})$ with $\dim_{\overline{F}}(Q') \le 3$ and $\crk(Q') = r_{Q'}$, replacing $N$ by $\ncrk(Q')$.
  \item Writing $R = \begin{pmatrix} R_1 & R_2 \end{pmatrix}$ along $\overline{F}^{p_Q^*} \oplus \overline{F}^{r - p_Q^*}$, there exists $W \in \GL_{c - r}(\overline{F})$ such that
  \[
    W R = \begin{pmatrix} R_{1, \mathrm{top}} & R_{2, \mathrm{top}} \\ 0 & R_{2, \mathrm{bot}} \end{pmatrix},
  \]
  where $R_{1, \mathrm{top}}$ has $k_t := \crk(R_1) = d^{\mathrm{col}}(R_1) = \ncrk(R_1) \le r_1^*$ nonzero rows, $R_{2, \mathrm{bot}} Q_{21} \equiv 0$ inside $\overline{F}^{r - p_Q^*}$, and the residual matrix $\mathcal{M} = \bigl(\begin{smallmatrix} P_{21} & Q_{21} \\ R_1 & 0 \end{smallmatrix}\bigr)$ satisfies $\crk(\mathcal{M}) \le r - r_R + k_t - s^*$ and $d^{\mathrm{col}}(\mathcal{M}) \ge d_Q - p_Q^* + k_t$. Consequently,
  \[
    2 N \le 3 r_R - k_t, \qquad N \le k_t + r - p_Q^*, \qquad 2 N \le 3\bigl(r - r_R + k_t - s^*\bigr) \le 3\bigl(r - r_R - (s^* - r_1^*)\bigr),
  \]
  and
  \begin{equation}\label{eq:mstar-col}
    3 N + d_Q + 6 r_R + 5 s^* - r_1^* - 5 k_t \le 6 r.
  \end{equation}
  In addition,
  \begin{equation}\label{eq:5N-side}
    5 N \le 3 r + 3(r_Q - r_R),
  \end{equation}
  and hence $\ncrk(L) \le \frac{8}{5} r$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1)--(2) We run a finite conjugation loop indexed by $\tau = 0, 1, \dots$ on $\{1, \dots, r_Q\}$ maintaining three invariants at step $\tau$:
\begin{itemize}[leftmargin=2em]
  \item[(I1)] a partition $\{1, \dots, r_Q\} = S_{\mathrm{col}}^{(\tau)} \sqcup S_{\mathrm{row}}^{(\tau)}$ in a conjugated basis of $\{1, \dots, r_Q\}$ (admissibly, preserving $t I_{r_Q}$);
  \item[(I2)] every vector $v \in \mathcal{K}$ vanishes identically on $S_{\mathrm{col}}^{(\tau)}$;
  \item[(I3)] the $2$-dimensional stacked pencil on columns $S_{\mathrm{row}}^{(\tau)}$ and rows $S_{\mathrm{col}}^{(\tau)} \sqcup \{r_Q + 1, \dots, r\}$ given by
  \[
    M^{(\tau)}(x, y) := \begin{pmatrix} P_{Q,\, S_{\mathrm{col}}^{(\tau)},\, S_{\mathrm{row}}^{(\tau)}}(x, y) \\ R_{Q,\, *,\, S_{\mathrm{row}}^{(\tau)}}(x, y) \end{pmatrix}
  \]
  satisfies $\mathcal{K}\big|_{S_{\mathrm{row}}^{(\tau)}} \subseteq \ker_{\overline{F}(x, y)}(M^{(\tau)})$.
\end{itemize}
Invariant~(I3) is a consequence of~(I2): if $v \in \mathcal{K}$ vanishes on $S_{\mathrm{col}}^{(\tau)}$, then $P_Q v \in \mathcal{K}$ also vanishes on $S_{\mathrm{col}}^{(\tau)}$ by~(I2), so $P_{Q, S_{\mathrm{col}}^{(\tau)}, S_{\mathrm{row}}^{(\tau)}} v_{S_{\mathrm{row}}^{(\tau)}} = (P_Q v)_{S_{\mathrm{col}}^{(\tau)}} \equiv 0$, and $R_{Q, *, S_{\mathrm{row}}^{(\tau)}} v_{S_{\mathrm{row}}^{(\tau)}} = R_Q v \equiv 0$.

Initialize at $\tau = 0$ with $S_{\mathrm{col}}^{(0)} := \emptyset$, $S_{\mathrm{row}}^{(0)} := \{1, \dots, r_Q\}$, and $M^{(0)} = R_Q$; (I1)--(I3) hold. At step $\tau$, if $S_{\mathrm{row}}^{(\tau)} = \emptyset$, set $T_{\mathrm{inj}}^{(\tau)} := \emptyset$ and terminate with $s^* = r_1^* = m_1^* = z_0^* = 0$ (and $\mathcal{K} = \{0\}$). Otherwise place $M^{(\tau)}(x, y)$ in KCF over $\overline{F}$~\cite[Ch.~XII]{Gan59} by left matrix $U_\tau$ (acting on rows $S_{\mathrm{col}}^{(\tau)} \sqcup \{r_Q + 1, \dots, r\}$) and right matrix $V_\tau \in \GL_{|S_{\mathrm{row}}^{(\tau)}|}(\overline{F})$ (acting on columns $S_{\mathrm{row}}^{(\tau)}$), using the convention in the proof of~\cite[Theorem~1.4(3)]{Tom26c} for degenerate pencils: if $M^{(\tau)} \equiv 0$, all columns are zero columns; if $\dim M^{(\tau)} = 1$, $M^{(\tau)} = \ell(x, y) C$ of rank $k$ has $k$ regular $1 \times 1$ blocks $(\ell)$ and $|S_{\mathrm{row}}^{(\tau)}| - k$ zero columns. Conjugate the index block $S_{\mathrm{row}}^{(\tau)}$ of $\{1, \dots, r_Q\}$ by $V_\tau$ (which preserves $t I_{r_Q}$ and leaves $S_{\mathrm{col}}^{(\tau)}$ and $\{r_Q + 1, \dots, r\}$ untouched); the transformed stacked block is $M_{\mathrm{post}}^{(\tau)} := M^{(\tau)} V_\tau$, and $\mathcal{K}$ updates under conjugation. Split $S_{\mathrm{row}}^{(\tau)} = T_{\mathrm{inj}}^{(\tau)} \sqcup T_{\mathrm{rest}}^{(\tau)}$, where $T_{\mathrm{inj}}^{(\tau)}$ indexes the columns of all regular and left-singular blocks of $U_\tau M_{\mathrm{post}}^{(\tau)}$ and $T_{\mathrm{rest}}^{(\tau)}$ indexes the columns of all right-singular blocks $L_{\varepsilon_i}$ ($\varepsilon_i \ge 1$) and zero columns.

If $T_{\mathrm{inj}}^{(\tau)} \neq \emptyset$, set $S_{\mathrm{col}}^{(\tau + 1)} := S_{\mathrm{col}}^{(\tau)} \sqcup T_{\mathrm{inj}}^{(\tau)}$ and $S_{\mathrm{row}}^{(\tau + 1)} := T_{\mathrm{rest}}^{(\tau)}$. Since the regular and left-singular blocks of $U_\tau M_{\mathrm{post}}^{(\tau)}$ are injective over $\overline{F}(x, y)$ on columns $T_{\mathrm{inj}}^{(\tau)}$, (I3) forces $\bigl(V_\tau^{-1}(v|_{S_{\mathrm{row}}^{(\tau)}})\bigr)_{T_{\mathrm{inj}}^{(\tau)}} \equiv 0$ for every $v \in \mathcal{K}$. This preserves~(I2) and~(I3) and strictly decreases $|S_{\mathrm{row}}^{(\tau)}|$. Because $|S_{\mathrm{row}}^{(\tau)}| \le r_Q$ is finite, the loop terminates at some step $\tau^* \le r_Q$ with $T_{\mathrm{inj}}^{(\tau^*)} = \emptyset$.

At termination $\tau^*$, set $S_{\mathrm{col}}^* := S_{\mathrm{col}}^{(\tau^*)}$, $S_{\mathrm{row}}^* := S_{\mathrm{row}}^{(\tau^*)}$, $s^* := |S_{\mathrm{row}}^*| \in [0, r_Q]$, and $M^* := M_{\mathrm{post}}^{(\tau^*)}$ (in the $V_{\tau^*}$-conjugated basis of $S_{\mathrm{row}}^*$). Since $T_{\mathrm{inj}}^{(\tau^*)} = \emptyset$,
\[
  U_{\tau^*} M^*(x, y) = \begin{pmatrix} \widetilde{R}_{\mathrm{right}}^*(x, y) & 0_{r_1^* \times z_0^*} \\ 0 & 0 \end{pmatrix},
\]
where $\widetilde{R}_{\mathrm{right}}^* = \bigoplus_{i = 1}^{m_1^*} L_{\varepsilon_i}(x, y)$ ($\varepsilon_i \ge 1$) has rank $r_1^* := \sum \varepsilon_i$, size $r_1^* \times (r_1^* + m_1^*)$, and $r_1^*$ nonzero rows (inside rows $S_{\mathrm{col}}^* \sqcup \{r_Q + 1, \dots, r\}$), with $s^* = r_1^* + m_1^* + z_0^*$. Apply the admissible row-basis change $\diag(I_{s^*}, U_{\tau^*})$ on $\overline{F}^r = \overline{F}^{S_{\mathrm{row}}^*} \oplus \overline{F}^{S_{\mathrm{col}}^* \cup \{r_Q + 1, \dots, r\}}$ and its inverse on columns $\{1, \dots, r\}$ of $B$. Let $S_1$ consist of the $s^*$ rows of $S_{\mathrm{row}}^*$ together with the $r_1^*$ nonzero rows of $U_{\tau^*} M^*$, so $p_Q^* := s^* + r_1^* \le s^* + (r - s^*) = r$, and let $S_2$ be the remaining $r - p_Q^*$ rows. On columns $S_{\mathrm{row}}^* \sqcup \mathrm{cols}(Q_Q)$, the bottom $r - p_Q^*$ rows of $U_{\tau^*} M^*$ vanish identically on $S_{\mathrm{row}}^*$, and by~(I2) $Q_Q$ vanishes identically on $S_{\mathrm{col}}^* \sqcup \{r_Q + 1, \dots, r\}$; applying $U_{\tau^*}$ leaves $Q_Q$ zero on all $r_1^*$ rows of $\widetilde{R}_{\mathrm{right}}^*$ and all $r - p_Q^*$ rows of $S_2$. Thus $Q$ has the block lower-triangular form of part~(1) with $q_Q^* := |S_{\mathrm{col}}^*| = r_Q - s^* \le r_Q \le b - r$.

At $(t, x, y) = (1, 0, 0)$, $\rank Q_{12}(1, 0, 0) = s^*$, so $\crk(Q_{12}) \ge s^*$. Conversely, since $\det(t I_{s^*} + P^*)$ is monic in $t$, the matrix $X := (t I_{s^*} + P^*)^{-1} Q_Q^*$ is well-defined over $\overline{F}(t, x, y)$ and equals the formal Laurent series $\sum_{k = 0}^\infty (-1)^k t^{-k - 1} (P^*(x, y))^k Q_Q^*(x, y)$ in $\overline{F}(x, y)((t^{-1}))$. Because $\mathcal{K}$ is $P_Q$-invariant and vanishes on $S_{\mathrm{col}}^*$, each column of $(P^*)^k Q_Q^*$ is the $S_{\mathrm{row}}^*$-restriction of $(P_Q)^k Q_Q \in \mathcal{K}$, hence annihilated by $\begin{pmatrix} \widetilde{R}_{\mathrm{right}}^* & 0 \end{pmatrix}$. Thus $(t I_{s^*} + P^*) X = Q_Q^*$ and $\begin{pmatrix} \widetilde{R}_{\mathrm{right}}^* & 0 \end{pmatrix} X = 0$ over $\overline{F}(t, x, y)$, so every column of $Q_{12}$ lies in the span of its first $s^*$ columns and $\crk(Q_{12}) = s^*$.

By~(I2)--(I3), $Q_Q^*$ has homogeneous degree-$1$ entries in $(x, y)$, satisfies $\crk(Q_Q^*) = \crk(Q_Q) = r_{Q_Q}$, and obeys $\begin{pmatrix} \widetilde{R}_{\mathrm{right}}^* & 0 \end{pmatrix} Q_Q^* \equiv 0$. Whenever $r_1^* \ge 1$, the presence of a right-singular block $L_{\varepsilon_i}$ ensures that $M^*$ is genuinely $2$-dimensional, and the UFD divisibility argument of~\cite[Lemma~2.3(1)]{Tom26d} at degree $d = 1$ forces $Q_Q^*$ to vanish on every block $L_{\varepsilon_i}$ with $\varepsilon_i \ge 2$ and confines its columns on each block $L_1$ to the $1$-dimensional span of $(-y, x)^T$; hence $r_{Q_Q} \le m_1^{(1)*} + z_0^*$, which also holds when $r_1^* = 0$ since $s^* = z_0^*$. We also obtain $N \le \ncrk(Q) \le p_Q^* + q_Q^* = r_Q + r_1^*$ and
\begin{align*}
  p_Q^* + 2 q_Q^* &= (s^* + r_1^*) + 2(r_Q - s^*) = 2 r_Q - (s^* - r_1^*) \\
  &= 2 r_Q - \dim_{\overline{F}(x, y)} \ker(M^*) \le 2 r_Q - \dim(\mathcal{K}) \le 2 r_Q - r_{Q_Q}.
\end{align*}
Nothing in~(1)--(2) uses $R$ or $B$, so the same loop applies to any such space $Q'$ with $\dim_{\overline{F}}(Q') \le 3$.

(3) Write $R_1(t, x, y) = (R_{1a}(t, x, y) \mid R_{1b}(t, x, y))$ along $S_{\mathrm{row}}^*$ ($s^*$ columns) and the $r_1^*$ nonzero rows of $U_{\tau^*} M^*$ ($r_1^*$ columns), with $R_{1\ell}(t, x, y) = t R_{1\ell}^{(t)} + R_{1\ell}^{(x, y)}(x, y)$. On columns $S_{\mathrm{row}}^*$, the identity $R Q \equiv 0$ becomes
\[
  R_{1a}(t I_{s^*} + P^*) + R_{1b}\begin{pmatrix} \widetilde{R}_{\mathrm{right}}^* & 0_{r_1^* \times z_0^*} \end{pmatrix} \equiv 0.
\]
Its $t^2$-coefficient is $R_{1a}^{(t)} = 0$, and its $t^1$-coefficient is then $R_{1a}(x, y) = -R_{1b}^{(t)} \begin{pmatrix} \widetilde{R}_{\mathrm{right}}^*(x, y) & 0_{r_1^* \times z_0^*} \end{pmatrix}$. Put $k_t := \rank_{\overline{F}}(R_{1b}^{(t)}) \le r_1^*$ and pick $W \in \GL_{c - r}(\overline{F})$ so that $W R_{1b}^{(t)}$ is supported in its top $k_t$ rows. On the remaining bottom rows, $(W R_{1b}^{(t)})_{\mathrm{bot}} = 0$, hence $(W R_{1a})_{\mathrm{bot}} \equiv 0$, and the $t^0$-term of $(W R_1)_{\mathrm{bot}} Q_{12} \equiv 0$ reduces to $(W R_{1b})_{\mathrm{bot}}(x, y)\, \widetilde{R}_{\mathrm{right}}^*(x, y) \equiv 0$. Because every block $L_{\varepsilon_i}$ has full row rank over $\overline{F}(x, y)$, $\widetilde{R}_{\mathrm{right}}^*$ has full row rank $r_1^*$ over $\overline{F}(x, y)$, so $(W R_{1b})_{\mathrm{bot}} \equiv 0$.

Thus $W R_1$ is supported in its top $k_t$ rows, so $d^{\mathrm{col}}(R_1) \le k_t$ and $\ncrk(R_1) \le k_t$; conversely, $\crk(R_1) \ge \rank(R_1(1, 0, 0)) = \rank(R_{1b}^{(t)}) = k_t$, so $k_t = \crk(R_1) = d^{\mathrm{col}}(R_1) = \ncrk(R_1) \le r_1^*$. Writing $W R = \bigl(\begin{smallmatrix} R_{1, \mathrm{top}} & R_{2, \mathrm{top}} \\ 0 & R_{2, \mathrm{bot}} \end{smallmatrix}\bigr)$, the bottom-left block of $(W R) Q \equiv 0$ gives $R_{2, \mathrm{bot}} Q_{21} \equiv 0$ inside $\overline{F}^{r - p_Q^*}$. By block upper-triangularity, $\crk(R_{2, \mathrm{bot}}) \le r_R - k_t$, and since $\dim R_{2, \mathrm{bot}} \le 3$ and $R_{2, \mathrm{bot}}$ has $r - p_Q^*$ columns,~\cite[Theorem~1.4(2)]{Tom26c} gives
\[
  N \le \ncrk(R) \le k_t + \ncrk(R_{2, \mathrm{bot}}) \le k_t + \min\Bigl(r - p_Q^*,\; \frac{3}{2}(r_R - k_t)\Bigr),
\]
proving $2 N \le 3 r_R - k_t$ and $N \le k_t + r - p_Q^*$.

Form the residual matrix $\mathcal{M} = \bigl(\begin{smallmatrix} P_{21} & Q_{21} \\ R_1 & 0 \end{smallmatrix}\bigr)$ of compression $(p_Q^*, q_Q^*)$ from Lemma~\ref{lem:m-comp-gen} ($\dim_{\overline{F}} \mathcal{M} \le 3$, $\ncrk(\mathcal{M}) \ge N$). At a generic point $B_0' \in L$ where $\mathcal{M}, R, R_1, Q_{12}$ attain their commutative ranks, let $\pi : \overline{F}^{c - r} \to \overline{F}^{c - r}/\im(R_1)$ be the quotient map, so $\dim \ker(\pi \circ R_2) = (r - p_Q^*) - (r_R - \rank(R_1))$. From $R_1 Q_{12} = 0$, $R P Q = 0$ on $Q_{12}$, and $R Q = 0$ on $Q_{21}$, $\mathcal{M}$ maps $W_0 := \im(Q_{12}) \oplus \overline{F}^{q_Q^*}$ (of codimension $p_Q^* - \rank(Q_{12})$) into $\ker(\pi \circ R_2) \oplus \{0\}$, so
\[
  \crk(\mathcal{M}) \le \dim \ker(\pi \circ R_2) + \bigl(p_Q^* - \rank(Q_{12})\bigr) = r - r_R + \rank(R_1) - \rank(Q_{12}) = r - r_R + k_t - s^*.
\]
By~\cite[Theorem~1.4(2)]{Tom26c}, $2 N \le 2\ncrk(\mathcal{M}) \le 3(r - r_R + k_t - s^*) \le 3(r - r_R - (s^* - r_1^*))$. Moreover, let $V_{\mathcal{M}} := \mathrm{span}\{\im \mathcal{M}\} \subseteq \overline{F}^{r - p_Q^*} \oplus \overline{F}^{c - r}$ and let $\pi_{\mathrm{bot}} : V_{\mathcal{M}} \to \overline{F}^{c - r}$ be the projection onto the bottom block. Then $\im(\pi_{\mathrm{bot}}) = \mathrm{span}\{\im R_1\}$ has dimension $d^{\mathrm{col}}(R_1) = k_t$, while $\ker(\pi_{\mathrm{bot}})$ contains $\mathrm{span}\{\im Q_{21}\} \oplus \{0\}$, whose dimension is at least $d_Q - p_Q^* = d_Q - s^* - r_1^*$ (since $Q_{11}, Q_{12}$ occupy only $p_Q^*$ rows of $Q$). Rank-nullity on $\pi_{\mathrm{bot}}$ and~\cite[Theorem~1.4(3)]{Tom26c} yield
\[
  d_Q - s^* - r_1^* + k_t \le d^{\mathrm{col}}(\mathcal{M}) \le 3\bigl(2\crk(\mathcal{M}) - N\bigr) \le 3\bigl(2(r - r_R + k_t - s^*) - N\bigr),
\]
which rearranges to~\eqref{eq:mstar-col}. Finally, adding $2 N \le 3(r - r_R - r_{Q_Q})$ to $3(N \le r_Q + r_{Q_Q})$ (from~\cite[Lemma~3.1(2) and Theorem~1.4(1)]{Tom26c}) gives~\eqref{eq:5N-side}; adding~\eqref{eq:5N-side} to its $R^T$-side counterpart $5 N \le 3 r + 3(r_R - r_Q)$ gives $10 N \le 6 r$, i.e., $\ncrk(L) \le \frac{8}{5} r$.
\end{proof}

We now perform the second stage of the Krylov reduction on $R_{2, \mathrm{bot}}^T$. Lemma~\ref{lem:second-stage} records the $z_0$-elimination bounds and span inequalities, and defines the residual submatrices $\mathcal{N}_{\mathrm{BIG}}$ and $\widetilde{\mathcal{N}}$, that we need to bring the upper bound on $\alpha_F(4)$ below $\frac{8}{5}$.

\begin{lemma}\label{lem:second-stage}
Under the hypotheses of Lemma~\ref{lem:krylov}, assume further that $N > \frac{1}{2} r$, and write $(s_Q, r_{1Q}, m_{1Q}, m_{1Q}^{(1)}, z_{0Q}, k_Q, r_{Q_Q})$ for the terminal parameters of Lemma~\ref{lem:krylov} applied to $Q(L)$ (with $p_Q^* = s_Q + r_{1Q}$, $q_Q^* = r_Q - s_Q$, $\overline{F}^r = S_1 \oplus S_2$, and $r_R' := \crk(R_{2, \mathrm{bot}}) \le r_R - k_Q$). Then $r_R' \ge 1$. Pick a basis $(B_0', B_1', B_2')$ of $\mathrm{span}(B_0, B_1, B_2)$ with $\rank R_{2, \mathrm{bot}}(B_0') = r_R'$ (writing $B = s A + t' B_0' + x' B_1' + y' B_2'$), and apply Lemma~\ref{lem:krylov}(1)--(2) to the space $Q' := R_{2, \mathrm{bot}}^T \subseteq \Mat_{(r - p_Q^*) \times (c - r - k_Q)}(\overline{F})$, obtaining parameters $(s_R', r_{1R}', m_{1R}', m_{1R}^{(1)'}, z_{0R}', r_{R_R}')$ with $p_R'^* := s_R' + r_{1R}' \le r - p_Q^*$, $q_R'^* := r_R' - s_R'$, $s_R' = r_{1R}' + m_{1R}' + z_{0R}'$, an admissible split $S_2 = S_{2a} \oplus S_{2b}$ ($\dim S_{2b} = p_R'^*$, $a := \dim S_{2a} = r - p_Q^* - p_R'^* \ge 0$), and row operations on rows $\{k_Q + 1, \dots, c - r\}$ of $W R$ giving
\[
  W R = \begin{pmatrix}
    R_{1, \mathrm{top}} & R_{2a, \mathrm{top}} & R_{2b, \mathrm{top}} \\
    0 & R_{2a, \mathrm{bot}, 1} & R_{2b, \mathrm{bot}, 1} \\
    0 & 0 & R_{2b, \mathrm{bot}, 2}
  \end{pmatrix},
\]
where $\crk(R_{2b, \mathrm{bot}, 2}) = s_R'$ and $R_{2a, \mathrm{bot}, 1}$ has $q_R'^*$ rows. Then:
\begin{enumerate}[label=(\arabic*)]
  \item Writing $Q_{21} = \binom{Q_{2a, 1}}{Q_{2b, 1}}$ along $S_2 = S_{2a} \oplus S_{2b}$, there exists $W' \in \GL_{q_Q^*}(\overline{F})$ acting on the $q_Q^*$ columns of $Q_{21}$ such that
  \[
    Q_{21} W' = \begin{pmatrix} Q_{2a, 1L} & Q_{2a, 1R} \\ Q_{2b, 1L} & 0 \end{pmatrix},
  \]
  where $Q_{2b, 1L}$ has $k_R' := \crk(Q_{2b, 1}) = d^{\mathrm{row}}(Q_{2b, 1}) = \ncrk(Q_{2b, 1}) \le \min(r_{1R}', q_Q^*)$ nonzero columns (with $k_R' = 0$ if $r_{1R}' = 0$), and $R_{2a, \mathrm{bot}, 1} Q_{2a, 1R} \equiv 0$ inside $S_{2a}$.
  \item Both stages satisfy the $z_0$-elimination bounds
  \[
    N \le r_Q + s_Q - z_{0Q} - k_Q \qquad \text{and} \qquad N - k_Q \le r_R' + s_R' - z_{0R}' - k_R'.
  \]
  \item We have
  \[
    d^{\mathrm{row}}(R_{1, \mathrm{top}}) \ge 3 k_Q + s_Q - 2 r_{1Q} - z_{0Q}, \qquad d^{\mathrm{col}}(Q_{2b, 1L}) \ge 3 k_R' + s_R' - 2 r_{1R}' - z_{0R}',
  \]
  and
  \[
    d^{\mathrm{col}}(R) \le 4 k_Q + 4 r_R' + 2 s_R' - 3 N.
  \]
  \item Along $\overline{F}^r = S_1 \oplus S_{2a} \oplus S_{2b}$, the submatrix
  \[
    \mathcal{N}_{\mathrm{BIG}} := \begin{pmatrix}
      P_{2b, 1} & P_{2b, 2a} & Q_{2b, 1L} \\
      R_{1, \mathrm{top}} & R_{2a, \mathrm{top}} & 0 \\
      0 & R_{2a, \mathrm{bot}, 1} & 0
    \end{pmatrix}
  \]
  satisfies $\dim_{\overline{F}} \mathcal{N}_{\mathrm{BIG}} \le 3$, $\ncrk(\mathcal{N}_{\mathrm{BIG}}) \ge N$, $\crk(\mathcal{N}_{\mathrm{BIG}}) \le r - r_Q + k_R' - s_R'$, $d^{\mathrm{row}}(\mathcal{N}_{\mathrm{BIG}}) \ge k_R' + d_R - s_R' - r_{1R}'$, and $d^{\mathrm{col}}(\mathcal{N}_{\mathrm{BIG}}) \ge k_Q + d^{\mathrm{col}}(Q_{2b, 1L})$. Consequently,
  \[
    2 N \le 3\bigl(r - r_Q + k_R' - s_R'\bigr),
  \]
  \[
    3 N + d_R + 6 r_Q + 5 s_R' - r_{1R}' - 5 k_R' \le 6 r, \qquad 3 N + k_Q + 6 r_Q + 7 s_R' - 2 r_{1R}' - 3 k_R' - z_{0R}' \le 6 r.
  \]
  \item The submatrix
  \[
    \widetilde{\mathcal{N}} := \begin{pmatrix} P_{2b, 1} & Q_{2b, 1L} \\ R_{1, \mathrm{top}} & 0 \end{pmatrix}
  \]
  satisfies $\dim_{\overline{F}} \widetilde{\mathcal{N}} \le 3$, $\ncrk(\widetilde{\mathcal{N}}) \ge N - a = N - r + s_Q + r_{1Q} + s_R' + r_{1R}'$, $\crk(\widetilde{\mathcal{N}}) \le r_{1Q} + r_{1R}'$, $d^{\mathrm{col}}(\widetilde{\mathcal{N}}) \ge k_Q + d^{\mathrm{col}}(Q_{2b, 1L})$, and $d^{\mathrm{row}}(\widetilde{\mathcal{N}}) \ge k_R' + d^{\mathrm{row}}(R_{1, \mathrm{top}})$. Consequently,
  \[
    3 N + 3 s_Q + 4 s_R' + k_Q + 3 k_R' - 3 r_{1Q} - 5 r_{1R}' - z_{0R}' \le 3 r,
  \]
  \[
    3 N + 4 s_Q + 3 s_R' + 3 k_Q + k_R' - 5 r_{1Q} - 3 r_{1R}' - z_{0Q} \le 3 r.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
If $r_R' = 0$, then $R_{2, \mathrm{bot}} \equiv 0$, so $N \le \ncrk(R) \le k_Q$. Since $k_Q \le r_{1Q} \le s_Q \le r_Q$ and $k_Q \le r_R$, we obtain $2 N \le 2 k_Q \le r_Q + r_R \le r$, contradicting $N > \frac{1}{2} r$. Hence $r_R' \ge 1$ (and in particular $r - p_Q^* \ge 1$ and $c - r - k_Q \ge 1$).

Applying Lemma~\ref{lem:krylov}(1)--(2) to $Q' = R_{2, \mathrm{bot}}^T$ acts on $S_2$ by an admissible conjugation $\diag(I_{p_Q^*}, U_2)$ on $\{1, \dots, r\}$ (leaving $S_1$, $Q_{11}$, $Q_{12}$, $R_{1, \mathrm{top}}$, and the zero block below $R_{1, \mathrm{top}}$ intact) and by row operations on rows $\{k_Q + 1, \dots, c - r\}$ of $W R$, putting
\begin{equation}\label{eq:r2b-term}
  R_{2b, \mathrm{bot}, 2}^T(t', x', y') = \begin{pmatrix} t' I_{s_R'} + P'^*(x', y') & Q'^*_Q(x', y') \\ \widetilde{R}'^*_{\mathrm{right}}(x', y') \;\; 0_{r_{1R}' \times z_{0R}'} & 0 \end{pmatrix}
\end{equation}
with $\crk(R_{2b, \mathrm{bot}, 2}) = s_R'$. Note that when $\dim_{\overline{F}} R_{2, \mathrm{bot}} \le 2$, the matrices $Q'(B_1')$ and $Q'(B_2')$ lie in the span of $Q'(B_0') = \diag(I_{r_R'}, 0)$ and a single second matrix $E$; since $I_{r_R'}$ is conjugation-invariant and contributes zero to $R_{Q'}$ and every off-diagonal block $P_{Q', S_{\mathrm{col}}^{(\tau)}, S_{\mathrm{row}}^{(\tau)}}$, every stacked pencil $M'^{(\tau)}(x', y')$ has dimension at most $1$. By the degenerate-pencil convention of Lemma~\ref{lem:krylov}, every nonzero block of $M'^{(\tau)}$ moves into $S_{\mathrm{col}}'$, terminating with $r_{1R}' = m_{1R}' = 0$, $s_R' = z_{0R}'$, $r_{R_R}' \le z_{0R}'$, $p_R'^* = s_R'$, $q_R'^* = r_R' - s_R'$, and $\ncrk(R_{2, \mathrm{bot}}) = r_R'$.

(1) Since $Q(A) = R(A) = 0$, both $R_{2, \mathrm{bot}}$ and $Q_{21}$ are homogeneous linear in $(t', x', y')$. On rows of $R_{2b, \mathrm{bot}, 2}$, the relation $R_{2, \mathrm{bot}} Q_{21} \equiv 0$ becomes $Q_{2b, 1}^T(t', x', y') R_{2b, \mathrm{bot}, 2}^T(t', x', y') \equiv 0$. Write $Q_{2b, 1}^T = (U_{1a} \mid U_{1b})$ along the $s_R'$ and $r_{1R}'$ column blocks of $S_{2b}$, with $U_{1\ell} = t' U_{1\ell}^{(t')} + U_{1\ell}^{(x', y')}(x', y')$. The $t'^2$- and $t'^1$-coefficients on the first $s_R'$ columns of $R_{2b, \mathrm{bot}, 2}^T$ give $U_{1a}^{(t')} = 0$ and
\[
  U_{1a}(x', y') = -U_{1b}^{(t')}\begin{pmatrix} \widetilde{R}'^*_{\mathrm{right}}(x', y') & 0_{r_{1R}' \times z_{0R}'} \end{pmatrix}.
\]
(If $r_{1R}' = 0$, this immediately gives $Q_{2b, 1} \equiv 0$ and $k_R' = 0$.) Set $k_R' := \rank_{\overline{F}}(U_{1b}^{(t')}) \le \min(r_{1R}', q_Q^*)$ and pick $W' \in \GL_{q_Q^*}(\overline{F})$ so that $(W')^T U_{1b}^{(t')}$ is supported in its top $k_R'$ rows. On the remaining $q_Q^* - k_R'$ rows, $((W')^T U_{1b}^{(t')})_{\mathrm{bot}} = 0$ implies $((W')^T U_{1a})_{\mathrm{bot}} \equiv 0$, and the $t'^0$-term reduces to $((W')^T U_{1b})_{\mathrm{bot}} \widetilde{R}'^*_{\mathrm{right}} \equiv 0$. Full row rank of $\widetilde{R}'^*_{\mathrm{right}}$ over $\overline{F}(x', y')$ then forces $((W')^T U_{1b})_{\mathrm{bot}} \equiv 0$. Thus $Q_{2b, 1} W'$ is supported in its first $k_R'$ columns ($Q_{2b, 1L}$), while evaluating at $(t', x', y') = (1, 0, 0)$ yields $\crk(Q_{2b, 1}) \ge k_R'$; hence $k_R' = \crk(Q_{2b, 1}) = d^{\mathrm{row}}(Q_{2b, 1}) = \ncrk(Q_{2b, 1}) \le \min(r_{1R}', q_Q^*)$. On rows of $R_{2a, \mathrm{bot}, 1}$ and the last $q_Q^* - k_R'$ columns of $Q_{21} W'$, $R_{2, \mathrm{bot}} (Q_{21} W') \equiv 0$ reduces to $R_{2a, \mathrm{bot}, 1} Q_{2a, 1R} \equiv 0$.

(2) We prove $N \le r_Q + s_Q - z_{0Q} - k_Q$ on $Q$; the second bound follows by the same argument on $(R_{2, \mathrm{bot}}^T, Q_{21}^T)$ using $N - k_Q \le \ncrk(R_{2, \mathrm{bot}})$ (which holds if $r_{1R}' = 0$, as $s_R' = z_{0R}'$, $k_R' = 0$, and $N - k_Q \le \ncrk(R_{2, \mathrm{bot}}) \le r_R' + r_{1R}' = r_R'$).

In the terminal coordinates of Lemma~\ref{lem:krylov}(1), partition the rows of $Q$ as $S_{\mathrm{right}}^* \sqcup Z_0 \sqcup J_M \sqcup S_2$ (sizes $s_Q - z_{0Q}$, $z_{0Q}$, $r_{1Q}$, $r - p_Q^*$, where $S_{\mathrm{row}}^* = S_{\mathrm{right}}^* \sqcup Z_0$ and $S_1 = S_{\mathrm{row}}^* \sqcup J_M$), and the columns of $Q$ as $S_{\mathrm{col}}^* \sqcup S_{\mathrm{right}}^* \sqcup Z_0 \sqcup \mathrm{cols}(Q_Q)$. Cover $Q$ by the $z_{0Q}$ rows of $Z_0$ and the $q_Q^* + (s_Q - z_{0Q}) = r_Q - z_{0Q}$ columns of $S_{\mathrm{col}}^* \sqcup S_{\mathrm{right}}^*$. On the uncovered rows $S_{\mathrm{right}}^* \sqcup J_M \sqcup S_2$ and uncovered columns $Z_0 \sqcup \mathrm{cols}(Q_Q)$: $Q$ vanishes on $S_2$ (since $Q_{22} \equiv 0$) and on $J_M$ (by Lemma~\ref{lem:krylov}(1)), while on $S_{\mathrm{right}}^*$ the diagonal block $t I_{s_Q}$ vanishes off the diagonal ($S_{\mathrm{right}}^* \cap Z_0 = \emptyset$), leaving only the $2$-dimensional pencil $H(x, y) := \bigl(P^*_{S_{\mathrm{right}}^*, Z_0}(x, y) \mid Q^*_{Q, S_{\mathrm{right}}^*}(x, y)\bigr)$ on $s_Q - z_{0Q}$ rows.

On rows $W R_{\mathrm{top}}$, Lemma~\ref{lem:krylov}(3) gives
\[
  R_{1, \mathrm{top}} = \Bigl(-R_{1b}^{(t)}\,\widetilde{R}_{\mathrm{right}}^*(x, y) \ \Big|\ 0_{k_Q \times z_{0Q}} \ \Big|\ t R_{1b}^{(t)} + R_{1b}^{(x, y)}(x, y)\Bigr),
\]
where $R_{1b}^{(t)} \in \Mat_{k_Q \times r_{1Q}}(\overline{F})$ has full row rank $k_Q$. Restricting $(W R) Q \equiv 0$ to rows $W R_{\mathrm{top}}$ and columns $Z_0 \sqcup \mathrm{cols}(Q_Q)$ yields $-R_{1b}^{(t)} \widetilde{R}_{\mathrm{right}}^*(x, y) H(x, y) \equiv 0$. Since $\widetilde{R}_{\mathrm{right}}^*$ has full row rank $r_{1Q}$ over $\overline{F}(x, y)$ and $R_{1b}^{(t)}$ has full row rank $k_Q$, the product $R_{1b}^{(t)} \widetilde{R}_{\mathrm{right}}^*$ has rank $k_Q$ over $\overline{F}(x, y)$, so $\crk(H) \le s_Q - z_{0Q} - k_Q$. Because $\dim_{\overline{F}}(H) \le 2$,~\cite[Theorem~1.4(1)]{Tom26c} yields $\ncrk(H) = \crk(H) \le s_Q - z_{0Q} - k_Q$, and therefore
\[
  N \le \ncrk(Q) \le z_{0Q} + (r_Q - z_{0Q}) + (s_Q - z_{0Q} - k_Q) = r_Q + s_Q - z_{0Q} - k_Q.
\]

(3) If $r_{1Q} = 0$, then $k_Q = 0$ and $s_Q = z_{0Q}$, so $3 k_Q + s_Q - 2 r_{1Q} - z_{0Q} = 0 \le d^{\mathrm{row}}(R_{1, \mathrm{top}})$. Assume $r_{1Q} \ge 1$ and write $\widetilde{R}_{\mathrm{right}}^*(x, y) = x E_1 + y E_2$ with $E_1, E_2 \in \Mat_{r_{1Q} \times (s_Q - z_{0Q})}(\overline{F})$ ($s_Q - z_{0Q} = r_{1Q} + m_{1Q}$). Every standard basis vector of $(\overline{F}^{r_{1Q} + m_{1Q}})^\vee$ appears as a row of $E_1$ or $E_2$ across the blocks $L_{\varepsilon_i}$, so the linear map $\Phi : (\overline{F}^{r_{1Q}})^\vee \oplus (\overline{F}^{r_{1Q}})^\vee \to (\overline{F}^{r_{1Q} + m_{1Q}})^\vee$, $(u_1, u_2) \mapsto u_1 E_1 + u_2 E_2$, is surjective. Put $V := \row(R_{1b}^{(t)}) \subseteq (\overline{F}^{r_{1Q}})^\vee$ ($\codim V = r_{1Q} - k_Q$). Then $V \oplus V$ has codimension $2(r_{1Q} - k_Q)$, so its image $\Phi(V \oplus V) = \mathrm{span}\{\row(R_{1a})\}$ has dimension at least $(s_Q - z_{0Q}) - 2(r_{1Q} - k_Q) = 2 k_Q + s_Q - 2 r_{1Q} - z_{0Q}$.

Let $U := \mathrm{span}\{\row(R_{1, \mathrm{top}})\} \subseteq (\overline{F}^{s_Q})^\vee \oplus (\overline{F}^{r_{1Q}})^\vee$ and let $\pi_1 : U \to (\overline{F}^{s_Q})^\vee$ be the projection onto the first $s_Q$ columns. Then $\dim \im(\pi_1) = d^{\mathrm{row}}(R_{1a}) \ge 2 k_Q + s_Q - 2 r_{1Q} - z_{0Q}$, while $\ker(\pi_1)$ contains $\row(R_{1, \mathrm{top}}(1, 0, 0)) = \{0\} \oplus \row(R_{1b}^{(t)})$ of dimension $k_Q$. Rank-nullity on $\pi_1$ yields $d^{\mathrm{row}}(R_{1, \mathrm{top}}) \ge 3 k_Q + s_Q - 2 r_{1Q} - z_{0Q}$, and the same argument on $Q_{2b, 1L}^T$ gives $d^{\mathrm{col}}(Q_{2b, 1L}) \ge 3 k_R' + s_R' - 2 r_{1R}' - z_{0R}'$.

For $d^{\mathrm{col}}(R)$, the top two row blocks of $W R$ occupy $k_Q$ and $q_R'^* = r_R' - s_R'$ rows, while the bottom block $R_{2b, \mathrm{bot}, 2}$ satisfies $\dim R_{2b, \mathrm{bot}, 2} \le 3$, $\crk(R_{2b, \mathrm{bot}, 2}) = s_R'$, and $\ncrk(R_{2b, \mathrm{bot}, 2}) \ge \ncrk(R) - k_Q - (r_R' - s_R') \ge N - k_Q - r_R' + s_R'$. By~\cite[Theorem~1.4(3)]{Tom26c},
\[
  d^{\mathrm{col}}(R) = d^{\mathrm{col}}(W R) \le k_Q + (r_R' - s_R') + 3\bigl(2 s_R' - (N - k_Q - r_R' + s_R')\bigr) = 4 k_Q + 4 r_R' + 2 s_R' - 3 N.
\]

(4) Every block of $\mathcal{N}_{\mathrm{BIG}}$ vanishes at $A = \diag(I_r, 0)$, so $\dim_{\overline{F}} \mathcal{N}_{\mathrm{BIG}} \le 3$. If we cover the $r - p_R'^*$ rows $S_1 \sqcup S_{2a}$ and the $p_R'^*$ columns $S_{2b}$ of $L$ (total $r$ lines), every entry outside $\mathcal{N}_{\mathrm{BIG}}$ vanishes identically (since $Q_{2b, 1R} = Q_{2b, 2} = 0$, $R_{1, \mathrm{bot}} = R_{2a, \mathrm{bot}, 2} = 0$, and the $(R, Q)$-block is $0$), so $\ncrk(\mathcal{N}_{\mathrm{BIG}}) \ge (r + N) - r = N$.

Write $Q = \binom{Q_{\mathrm{top}}}{Q_{2b}}$ along $(S_1 \oplus S_{2a}) \oplus S_{2b}$, where $\crk(Q_{2b}) = \crk(Q_{2b, 1L}) = k_R'$. At a generic point $B_0'' \in L$ where $\mathcal{N}_{\mathrm{BIG}}, Q, Q_{2b}, R_{2b, \mathrm{bot}, 2}$ attain their commutative ranks, set $K_Q := \ker(Q_{2b}) \subseteq \overline{F}^{b - r}$ ($\codim K_Q = k_R'$). Then $U_0 := \im(Q_{\mathrm{top}}|_{K_Q}) \subseteq S_1 \oplus S_{2a}$ has dimension $\rank(Q) - \rank(Q_{2b}) = r_Q - k_R'$. For any $v = Q_{\mathrm{top}} w \in U_0$ ($w \in K_Q$, so $Q w = \binom{v}{0}$), row blocks 2 and 3 of $\mathcal{N}_{\mathrm{BIG}}$ annihilate $v$ because $(W R) Q w = 0$, and row block 1 maps $v$ into $\ker(R_{2b, \mathrm{bot}, 2})$ because $(W R_{\mathrm{bot}, 2}) P Q w = 0$ and $W R_{\mathrm{bot}, 2}$ is supported on $S_{2b}$. On the last $k_R'$ columns $\overline{F}^{k_R'}$, row blocks 2 and 3 are $0$ and $Q_{2b, 1L}$ maps into $\ker(R_{2b, \mathrm{bot}, 2})$ since $R_{2b, \mathrm{bot}, 2} Q_{2b, 1L} = 0$. Hence $\mathcal{N}_{\mathrm{BIG}}$ maps $W_1 := U_0 \oplus \overline{F}^{k_R'}$ (of codimension $(r - p_R'^*) - (r_Q - k_R')$ in $S_1 \oplus S_{2a} \oplus \overline{F}^{k_R'}$) into $\ker(R_{2b, \mathrm{bot}, 2}) \oplus \{0\} \oplus \{0\}$ (of dimension $p_R'^* - s_R'$), so
\[
  \crk(\mathcal{N}_{\mathrm{BIG}}) \le (p_R'^* - s_R') + (r - p_R'^* - r_Q + k_R') = r - r_Q + k_R' - s_R'.
\]
By~\cite[Theorem~1.4(2)]{Tom26c}, $2 N \le 3(r - r_Q + k_R' - s_R')$.

Project $V_{\mathrm{row}}(\mathcal{N}_{\mathrm{BIG}}) \subseteq (S_1 \oplus S_{2a})^\vee \oplus (\overline{F}^{k_R'})^\vee$ onto $(\overline{F}^{k_R'})^\vee$. Its image is $\mathrm{span}\{\row(Q_{2b, 1L})\}$ of dimension $k_R'$, while its kernel contains the row-span of $\bigl(\begin{smallmatrix} R_{1, \mathrm{top}} & R_{2a, \mathrm{top}} \\ 0 & R_{2a, \mathrm{bot}, 1} \end{smallmatrix}\bigr)$, which is the restriction of $W R$ to the $r - p_R'^*$ columns $S_1 \oplus S_{2a}$ and thus has dimension at least $d_R - p_R'^* = d_R - s_R' - r_{1R}'$. Rank-nullity and~\cite[Theorem~1.4(3)]{Tom26c} yield
\[
  k_R' + d_R - s_R' - r_{1R}' \le d^{\mathrm{row}}(\mathcal{N}_{\mathrm{BIG}}) \le 3\bigl(2(r - r_Q + k_R' - s_R') - N\bigr),
\]
which rearranges to $3 N + d_R + 6 r_Q + 5 s_R' - r_{1R}' - 5 k_R' \le 6 r$.

Similarly, project the column-span space $V_{\mathrm{col}}(\mathcal{N}_{\mathrm{BIG}}) \subseteq S_{2b} \oplus \overline{F}^{k_Q} \oplus \overline{F}^{q_R'^*}$ onto $\overline{F}^{k_Q} \oplus \overline{F}^{q_R'^*}$. Its kernel contains $\mathrm{span}\{\im(Q_{2b, 1L})\} \oplus \{0\} \oplus \{0\}$ of dimension $d^{\mathrm{col}}(Q_{2b, 1L})$, and its image contains $\mathrm{span}\{\im(R_{1, \mathrm{top}})\} \oplus \{0\}$ of dimension $k_Q$ (since row block 3 is zero on $S_1$). Thus $d^{\mathrm{col}}(\mathcal{N}_{\mathrm{BIG}}) \ge k_Q + d^{\mathrm{col}}(Q_{2b, 1L})$. By part~(3) and~\cite[Theorem~1.4(3)]{Tom26c},
\[
  k_Q + (3 k_R' + s_R' - 2 r_{1R}' - z_{0R}') \le 3\bigl(2(r - r_Q + k_R' - s_R') - N\bigr),
\]
which rearranges to $3 N + k_Q + 6 r_Q + 7 s_R' - 2 r_{1R}' - 3 k_R' - z_{0R}' \le 6 r$.

(5) Deleting the $a = r - p_Q^* - p_R'^*$ columns $S_{2a}$ from $\mathcal{N}_{\mathrm{BIG}}$ removes column block 2 and zeroes row block 3, leaving only $\widetilde{\mathcal{N}}$ nonzero. Hence $\dim_{\overline{F}} \widetilde{\mathcal{N}} \le 3$ and $\ncrk(\widetilde{\mathcal{N}}) \ge N - a = N - r + s_Q + r_{1Q} + s_R' + r_{1R}'$.

At a generic point $B_0'' \in L$, put $W_0 := \im(Q_{12}) \oplus \overline{F}^{k_R'} \subseteq S_1 \oplus \overline{F}^{k_R'}$ (codimension $p_Q^* - s_Q = r_{1Q}$). On $W_0$, the bottom block $(R_{1, \mathrm{top}} \mid 0)$ vanishes (as $R_{1, \mathrm{top}} Q_{12} = 0$), while the top block $(P_{2b, 1} \mid Q_{2b, 1L})$ maps $W_0$ into $\ker(R_{2b, \mathrm{bot}, 2})$ (dimension $r_{1R}'$, since $(W R_{\mathrm{bot}, 2}) P Q_{\cdot, 2} = 0$ and $R_{2b, \mathrm{bot}, 2} Q_{2b, 1L} = 0$). Hence $\crk(\widetilde{\mathcal{N}}) \le r_{1Q} + r_{1R}'$.

Projecting $V_{\mathrm{col}}(\widetilde{\mathcal{N}}) \subseteq S_{2b} \oplus \overline{F}^{k_Q}$ onto $\overline{F}^{k_Q}$ has image $\mathrm{span}\{\im(R_{1, \mathrm{top}})\}$ (dimension $k_Q$) and kernel containing $\mathrm{span}\{\im(Q_{2b, 1L})\} \oplus \{0\}$, so $d^{\mathrm{col}}(\widetilde{\mathcal{N}}) \ge k_Q + d^{\mathrm{col}}(Q_{2b, 1L})$; symmetrically, projecting $V_{\mathrm{row}}(\widetilde{\mathcal{N}})$ onto $(\overline{F}^{k_R'})^\vee$ gives $d^{\mathrm{row}}(\widetilde{\mathcal{N}}) \ge k_R' + d^{\mathrm{row}}(R_{1, \mathrm{top}})$. By~\cite[Theorem~1.4(3)]{Tom26c} and part~(3),
\[
  k_Q + (3 k_R' + s_R' - 2 r_{1R}' - z_{0R}') \le 3\bigl(2(r_{1Q} + r_{1R}') - (N - r + s_Q + r_{1Q} + s_R' + r_{1R}')\bigr),
\]
\[
  k_R' + (3 k_Q + s_Q - 2 r_{1Q} - z_{0Q}) \le 3\bigl(2(r_{1Q} + r_{1R}') - (N - r + s_Q + r_{1Q} + s_R' + r_{1R}')\bigr),
\]
which rearrange to the two stated inequalities.
\end{proof}

\section{Upper Bound Below \texorpdfstring{$8/5$}{8/5}, Bilinear Syzygies, and Small-Rank Maxima}\label{sec:alpha4}

We now prove Theorem~\ref{thm:alpha4-below-8-5}(1), establish the bilinear syzygy lemma and Theorem~\ref{thm:syzygy-families}, and finish Theorem~\ref{thm:alpha4-below-8-5}(2).

\begin{proof}[Proof of Theorem~\ref{thm:alpha4-below-8-5}(1)]
Let $L \subseteq \Mat_{c \times b}(F)$ satisfy $\dim_F(L) \le 4$ and $r := \crk(L) \ge 0$. If $r = 0$, then $L = \{0\}$. Assume $r \ge 1$. By~\cite[Lemma~2.1]{Tom26c}, pass to $L_{\overline{F}}$ and set $N := \ncrk(L_{\overline{F}}) - r$. If $N \le \frac{1}{2} r$, then $N < \frac{97}{162} r$ and there is nothing to prove. Assume $N > \frac{1}{2} r$. Then $b, c \ge r + N > r$, $\dim_{\overline{F}}(L_{\overline{F}}) = 4$ by~\cite[Theorem~1.4(2)]{Tom26c}, $\dim_{\overline{F}} Q = \dim_{\overline{F}} R = 3$ by Theorem~\ref{thm:4d-span}(1), and $2 N \le 3 r_Q, 3 r_R$ implies $r_Q, r_R \ge 1$ (while $r_Q \le b - r$ and $r_R \le c - r$ hold by the dimensions of $Q$ and $R$). Hence Lemmas~\ref{lem:krylov} and~\ref{lem:second-stage} apply.

We add the following $17$ inequalities with the indicated weights:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item $N - r_Q - r_{Q_Q} \le 0$ (\cite[Lemma~3.1(2) and Theorem~1.4(1)]{Tom26c}, weight $178$);
  \item $N - r_Q - r_{1Q} \le 0$ (Lemma~\ref{lem:krylov}(2), weight $19$);
  \item $r_{Q_Q} + r_{1Q} - s_Q \le 0$ (Lemma~\ref{lem:krylov}(2), weight $178$);
  \item $k_Q - r_{1Q} \le 0$ (Lemma~\ref{lem:krylov}(3), weight $35$);
  \item $3 N + d_Q + 6 r_R + 5 s_Q - r_{1Q} - 5 k_Q \le 6 r$ (equation~\eqref{eq:mstar-col}, weight $20$);
  \item $3 N + d_R + 6 r_R + 12 r_Q - 5 d_Q \le 7 r$ (\cite[Lemma~2.1(2)]{Tom26d} at $(d_Q, 0)$, weight $5$);
  \item $3 N + d_Q + 6 r_Q + 12 r_R - 5 d_R \le 7 r$ (\cite[Lemma~2.1(4)]{Tom26d} at $(0, d_R)$, weight $5$);
  \item $r_R' + k_Q - r_R \le 0$ (Lemma~\ref{lem:krylov}(3), weight $210$);
  \item $N - k_Q - r_R' - r_{R_R}' \le 0$ ($R_{2, \mathrm{bot}}^T$-side~\cite[Lemma~3.1(2) and Theorem~1.4(1)]{Tom26c}, weight $178$);
  \item $N - k_Q - r_R' - r_{1R}' \le 0$ ($R_{2, \mathrm{bot}}^T$-side Lemma~\ref{lem:krylov}(2), weight $19$);
  \item $r_{R_R}' + r_{1R}' - s_R' \le 0$ ($R_{2, \mathrm{bot}}^T$-side Lemma~\ref{lem:krylov}(2), weight $178$);
  \item $k_R' - r_{1R}' \le 0$ (Lemma~\ref{lem:second-stage}(1), weight $35$);
  \item $3 N + d_R + 6 r_Q + 5 s_R' - r_{1R}' - 5 k_R' \le 6 r$ (Lemma~\ref{lem:second-stage}(4), weight $20$);
  \item $N - r_Q - s_Q + z_{0Q} + k_Q \le 0$ (Lemma~\ref{lem:second-stage}(2), weight $13$);
  \item $N - k_Q - r_R' - s_R' + z_{0R}' + k_R' \le 0$ (Lemma~\ref{lem:second-stage}(2), weight $13$);
  \item $3 N + 3 s_Q + 4 s_R' + k_Q + 3 k_R' - 3 r_{1Q} - 5 r_{1R}' - z_{0R}' \le 3 r$ (Lemma~\ref{lem:second-stage}(5), weight $13$);
  \item $3 N + 4 s_Q + 3 s_R' + 3 k_Q + k_R' - 5 r_{1Q} - 3 r_{1R}' - z_{0Q} \le 3 r$ (Lemma~\ref{lem:second-stage}(5), weight $13$).
\end{enumerate}
The resulting coefficients are as follows; all $15$ auxiliary variables drop out:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
  \item $N$: $2(178 + 19 + 60 + 15 + 13 + 39) = 648$;
  \item $r_Q$: $-178 - 19 + 60 + 30 + 120 - 13 = 0$; \quad $r_R$: $120 + 30 + 60 - 210 = 0$;
  \item $d_Q$: $20 - 25 + 5 = 0$; \quad $d_R$: $5 - 25 + 20 = 0$;
  \item $r_{Q_Q}$: $-178 + 178 = 0$; \quad $r_{R_R}'$: $-178 + 178 = 0$;
  \item $s_Q$: $-178 + 100 - 13 + 39 + 52 = 0$; \quad $s_R'$: $-178 + 100 - 13 + 52 + 39 = 0$;
  \item $r_{1Q}$: $-19 + 178 - 35 - 20 - 39 - 65 = 0$; \quad $r_{1R}'$: $-19 + 178 - 35 - 20 - 65 - 39 = 0$;
  \item $k_Q$: $35 - 100 + 210 - 178 - 19 + 13 - 13 + 13 + 39 = 0$; \quad $k_R'$: $35 - 100 + 13 + 39 + 13 = 0$;
  \item $r_R'$: $210 - 178 - 19 - 13 = 0$; \quad $z_{0Q}, z_{0R}'$: $13 - 13 = 0$;
  \item right-hand side: $(120 + 35 + 35 + 120 + 39 + 39)\, r = 388\, r$.
\end{itemize}
Therefore $648\, N \le 388\, r$. Dividing by $4$ gives $162\, N \le 97\, r$, so $\ncrk_F(L) = r + N \le \frac{259}{162}\, r$ and $\alpha_F(4) \le \frac{259}{162} < \frac{8}{5}$. For $r = 5 t$ ($t \ge 1$), $\frac{259}{162} \cdot 5 t = 8 t - \frac{t}{162} < 8 t$, hence $M_{F, 4}(5 t) \le 8 t - 1$.
\end{proof}

We next prove Proposition~\ref{prop:bilinear-syzygy}.

\begin{proposition}\label{prop:bilinear-syzygy}
Under the hypotheses of Lemma~\ref{lem:second-stage}, suppose that $k_Q = r_{1Q}$ and $k_R' = r_{1R}'$. Then there exist constant matrices $W_1 \in \Mat_{k_R' \times p_Q^*}(\overline{F})$ and $A_1 \in \Mat_{p_R'^* \times k_Q}(\overline{F})$ such that
\[
  P_{2b, 1} = Q_{2b, 1L}\, W_1 + A_1\, R_{1, \mathrm{top}}.
\]
Consequently, $\ncrk(\widetilde{\mathcal{N}}) = k_Q + k_R' = r_{1Q} + r_{1R}'$ and
\[
  N \le \ncrk(\mathcal{N}_{\mathrm{BIG}}) \le a + r_{1Q} + r_{1R}' = r - s_Q - s_R'.
\]
\end{proposition}

\begin{proof}
Let $\mathcal{R} := \overline{F}[t, x, y] = \overline{F}[t', x', y']$ be the graded polynomial ring in $3$ variables, where $(t, x, y)$ and $(t', x', y')$ are related by a $\GL_3(\overline{F})$ change of variables. Write
\begin{align*}
  Q_{12}^{\circ} &:= \begin{pmatrix} t I_{s_Q} + P^*(x, y) \\ \widetilde{R}_{\mathrm{right}}^*(x, y) \;\; 0 \end{pmatrix} \in \Mat_{p_Q^* \times s_Q}(\mathcal{R}_1), \\
  R_{2b}^{\circ} &:= \begin{pmatrix} t' I_{s_R'} + (P'^*(x', y'))^T & \begin{pmatrix} (\widetilde{R}'^*_{\mathrm{right}}(x', y'))^T \\ 0 \end{pmatrix} \end{pmatrix} \in \Mat_{s_R' \times p_R'^*}(\mathcal{R}_1)
\end{align*}
for the first $s_Q$ columns of $Q_{12}$ and the first $s_R'$ rows of $R_{2b, \mathrm{bot}, 2}$ (from~\eqref{eq:r2b-term}). Since $k_Q = r_{1Q}$ and $k_R' = r_{1R}'$, row operations on $R_{1, \mathrm{top}}$ and column operations on $Q_{2b, 1L}$ normalize $R_{1b}^{(t)} = I_{r_{1Q}}$ and $U_{1b}^{(t')} = I_{r_{1R}'}$, so
\begin{align*}
  R_1 &:= R_{1, \mathrm{top}} = \Bigl(-\widetilde{R}_{\mathrm{right}}^*(x, y) \ \Big|\ 0_{r_{1Q} \times z_{0Q}} \ \Big|\ t I_{r_{1Q}} + B_Q(x, y)\Bigr), \\
  Q_{2bL} &:= Q_{2b, 1L} = \begin{pmatrix} -(\widetilde{R}'^*_{\mathrm{right}}(x', y'))^T \\ 0_{z_{0R}' \times r_{1R}'} \\ t' I_{r_{1R}'} + B_R'(x', y') \end{pmatrix}.
\end{align*}
Because $S_{2b} \cap S_1 = \emptyset$, the matrix $P := P_{2b, 1} \in \Mat_{p_R'^* \times p_Q^*}(\mathcal{R}_1)$ vanishes at $A = \diag(I_r, 0)$, and $(W R_{\mathrm{bot}, 2}) P Q_{\cdot, 2} \equiv 0$ yields $R_{2b}^{\circ}\, P\, Q_{12}^{\circ} \equiv 0$.

We first establish two auxiliary claims over $\mathcal{R}$.

\emph{Claim A (Exactness over $\mathcal{R}$).} We have $\ker_{\mathcal{R}}(R_{2b}^{\circ}) = \im_{\mathcal{R}}(Q_{2bL})$ and $\ker_{\mathcal{R}}^{\mathrm{left}}(Q_{12}^{\circ}) = \im_{\mathcal{R}}^{\mathrm{left}}(R_1)$; moreover, if an input vector is homogeneous of total degree $d \ge 1$, the corresponding quotient vector is homogeneous of degree $d - 1$ (since $Q_{2bL}$ and $R_1$ are homogeneous of degree $1$).

To prove Claim A, let $\mathbf{z} = \binom{z_1}{z_2} \in \mathcal{R}^{s_R'} \oplus \mathcal{R}^{r_{1R}'}$ satisfy $R_{2b}^{\circ} \mathbf{z} \equiv 0$. Dividing $z_2$ in $\overline{F}[x', y'][t']^{r_{1R}'}$ by the monic linear matrix $t' I_{r_{1R}'} + B_R'(x', y')$ writes $z_2 = (t' I_{r_{1R}'} + B_R') w + u_2(x', y')$ with $w \in \mathcal{R}^{r_{1R}'}$ and $u_2 \in \overline{F}[x', y']^{r_{1R}'}$ independent of $t'$ (with $w$ homogeneous of degree $d - 1$ if $\mathbf{z}$ is homogeneous of degree $d \ge 1$). Set $\tilde{\mathbf{z}} := \mathbf{z} - Q_{2bL} w = \binom{\tilde{z}_1}{u_2} \in \ker_{\mathcal{R}}(R_{2b}^{\circ})$. Then
\[
  \bigl(t' I_{s_R'} + (P'^*(x', y'))^T\bigr)\tilde{z}_1 + \begin{pmatrix} (\widetilde{R}'^*_{\mathrm{right}}(x', y'))^T \\ 0 \end{pmatrix} u_2(x', y') \equiv 0.
\]
The second term has degree $0$ in $t'$, whereas if $\tilde{z}_1 \not\equiv 0$ of $t'$-degree $d' \ge 0$, the first term has nonzero $t'^{d' + 1}$-coefficient equal to $\mathrm{lc}_{t'}(\tilde{z}_1)$. Thus $\tilde{z}_1 \equiv 0$, leaving $(\widetilde{R}'^*_{\mathrm{right}})^T u_2 \equiv 0$. Because $\widetilde{R}'^*_{\mathrm{right}} = \bigoplus L_{\varepsilon_i}$ has full row rank $r_{1R}'$ over $\overline{F}(x', y')$, its transpose is injective, forcing $u_2 \equiv 0$ and $\mathbf{z} = Q_{2bL} w$. The same argument on $(Q_{12}^{\circ})^T$ gives $\ker_{\mathcal{R}}^{\mathrm{left}}(Q_{12}^{\circ}) = \im_{\mathcal{R}}^{\mathrm{left}}(R_1)$.

\emph{Claim B (Everywhere full column rank of $Q_{2bL}$).} For every nonzero $(t_0', x_0', y_0') \in \overline{F}^3 \setminus \{0\}$, $Q_{2bL}(t_0', x_0', y_0')$ has full column rank $r_{1R}'$.

Indeed, if $(x_0', y_0') \neq (0, 0)$, then each block $L_\varepsilon(x_0', y_0')$ has full row rank $\varepsilon$ (its $\varepsilon \times \varepsilon$ minors on the first and last $\varepsilon$ columns are $(x_0')^\varepsilon$ and $(y_0')^\varepsilon$), so $-(\widetilde{R}'^*_{\mathrm{right}}(x_0', y_0'))^T$ has full column rank $r_{1R}'$. If $(x_0', y_0') = (0, 0)$ and $t_0' \neq 0$, the bottom block $t_0' I_{r_{1R}'}$ has full column rank $r_{1R}'$. In particular, expanding $Q_{2bL}(t, x, y) = t Q_{2bL}^{(t)} + Q_{2bL}^{(x, y)}(x, y)$ in the $(t, x, y)$ basis, the constant matrix $Q_{2bL}^{(t)} = Q_{2bL}(1, 0, 0)$ has full column rank $r_{1R}'$.

We now prove the decomposition of $P$. Applying Claim A columnwise to $P Q_{12}^{\circ} \in \Mat_{p_R'^* \times s_Q}(\mathcal{R}_2)$ yields a matrix $W_0$ in $\Mat_{r_{1R}' \times s_Q}(\mathcal{R}_1)$ with $P Q_{12}^{\circ} \equiv Q_{2bL} W_0$. Write $W_0(t, x, y) = t C_1 + W_0^{(x, y)}(x, y)$ ($C_1 \in \Mat_{r_{1R}' \times s_Q}(\overline{F})$) and set $\widetilde{P} := P - Q_{2bL}(C_1 \mid 0_{r_{1R}' \times r_{1Q}})$. Then
\[
  \widetilde{P}\, Q_{12}^{\circ} \equiv Q_{2bL}\, \widetilde{W}_0(x, y), \qquad \widetilde{W}_0(x, y) := W_0^{(x, y)}(x, y) - C_1 P^*(x, y) \in \Mat_{r_{1R}' \times s_Q}(\overline{F}[x, y]_1).
\]
Write $\widetilde{P} = (\widetilde{P}_a \mid \widetilde{P}_b)$ along $s_Q$ and $r_{1Q}$ columns. Because the right-hand side has $t$-degree at most $1$, the $t^2$-coefficient of $\widetilde{P} Q_{12}^{\circ} \equiv Q_{2bL} \widetilde{W}_0$ yields $\widetilde{P}_a^{(t)} = 0$. Set $\widehat{P} := \widetilde{P} - \widetilde{P}_b^{(t)} R_1$. Since $R_1 Q_{12}^{\circ} \equiv 0$, we retain $\widehat{P} Q_{12}^{\circ} \equiv Q_{2bL} \widetilde{W}_0(x, y)$, while $\widehat{P}_a^{(t)} = 0$ and $\widehat{P}_b^{(t)} = 0$, so $\widehat{P} = \widehat{P}(x, y)$ is independent of $t$. The $t^1$-coefficient then gives $\widehat{P}_a(x, y) = Q_{2bL}^{(t)} \widetilde{W}_0(x, y)$.

Put $K_0 := \ker_{\overline{F}(x, y)}(\widetilde{R}_{\mathrm{right}}^* \;\; 0) \subseteq \overline{F}(x, y)^{s_Q}$. From the $t^0$-term of $R_1 Q_{12}^{\circ} \equiv 0$, we obtain $(\widetilde{R}_{\mathrm{right}}^* \;\; 0) P^* = B_Q (\widetilde{R}_{\mathrm{right}}^* \;\; 0)$, so $K_0$ is $P^*$-invariant. Since $t I_{s_Q} + P^*$ has monic characteristic polynomial in $t$, it is invertible on $K_0 \otimes_{\overline{F}(x, y)} \overline{F}(t, x, y)$; hence for any $v(x, y) \in K_0$, the vector $u := (t I_{s_Q} + P^*)^{-1} v \in K_0 \otimes \overline{F}(t, x, y)$ satisfies $Q_{12}^{\circ} u = \binom{v}{0}$. Multiplying $\widehat{P} Q_{12}^{\circ} \equiv Q_{2bL} \widetilde{W}_0$ on the right by $u$ and on the left by $R_{2b}^{\circ}$ gives
\[
  R_{2b}^{\circ}(t, x, y)\,\bigl(Q_{2bL}^{(t)} \widetilde{W}_0(x, y) v(x, y)\bigr) = R_{2b}^{\circ}\, \widehat{P}_a\, v = R_{2b}^{\circ}\, \widehat{P}\, Q_{12}^{\circ}\, u = R_{2b}^{\circ}\, Q_{2bL}\, \widetilde{W}_0\, u \equiv 0.
\]
Clearing denominators in $\overline{F}[x, y]$ produces a polynomial vector $\mathbf{f}(x, y) \in \overline{F}[x, y]^{p_R'^*}$ independent of $t$ with $R_{2b}^{\circ} \mathbf{f} \equiv 0$. By Claim A, $\mathbf{f} = Q_{2bL} h$ for some $h \in \mathcal{R}^{r_{1R}'}$; if $h \not\equiv 0$ of $t$-degree $d \ge 0$, the $t^{d + 1}$-coefficient of $Q_{2bL} h$ is $Q_{2bL}^{(t)} \mathrm{lc}_t(h) \neq 0$ by Claim B, contradicting $\deg_t(\mathbf{f}) = 0$. Thus $\mathbf{f} \equiv 0$, and Claim B yields $\widetilde{W}_0(x, y) v(x, y) \equiv 0$ for every $v \in K_0$.

On each block $L_\varepsilon(x, y)$, the kernel generator $v_\varepsilon(x, y) = (y^\varepsilon, -x y^{\varepsilon - 1}, \dots, (-1)^\varepsilon x^\varepsilon)^T$ forces any homogeneous linear row vector $w^T(x, y) = (a_0 x + b_0 y, \dots, a_\varepsilon x + b_\varepsilon y)$ with $w^T v_\varepsilon \equiv 0$ to satisfy $b_0 = 0$, $a_\varepsilon = 0$, and $(-1)^j(b_j - a_{j - 1}) = 0$, i.e., $b_j = a_{j - 1}$ ($1 \le j \le \varepsilon$, in any characteristic), so $w^T = (a_0, \dots, a_{\varepsilon - 1}) L_\varepsilon(x, y)$; on each of the $z_{0Q}$ zero columns, $e_j \in K_0$ forces $w_j \equiv 0$. Hence there exists a constant matrix $C_2 \in \Mat_{r_{1R}' \times r_{1Q}}(\overline{F})$ with $\widetilde{W}_0(x, y) = C_2(\widetilde{R}_{\mathrm{right}}^* \;\; 0)$. Setting $P^{\sharp} := \widehat{P} - Q_{2bL}(0_{r_{1R}' \times s_Q} \mid C_2)$ gives $P^{\sharp} Q_{12}^{\circ} = Q_{2bL} \widetilde{W}_0 - Q_{2bL} \widetilde{W}_0 \equiv 0$. By Claim A, $P^{\sharp} = A_2 R_1$ for a constant matrix $A_2 \in \Mat_{p_R'^* \times r_{1Q}}(\overline{F})$. Unwinding the subtractions (and undoing the constant normalizations of $R_{1b}^{(t)}$ and $U_{1b}^{(t')}$) yields $P_{2b, 1} = Q_{2b, 1L} W_1 + A_1 R_{1, \mathrm{top}}$.

In $\widetilde{\mathcal{N}} = \bigl(\begin{smallmatrix} P_{2b, 1} & Q_{2b, 1L} \\ R_{1, \mathrm{top}} & 0 \end{smallmatrix}\bigr)$, constant column operations using $Q_{2b, 1L}$ and constant row operations using $R_{1, \mathrm{top}}$ zero $P_{2b, 1}$ identically, leaving $\bigl(\begin{smallmatrix} 0 & Q_{2b, 1L} \\ R_{1, \mathrm{top}} & 0 \end{smallmatrix}\bigr)$ of non-commutative rank $k_Q + k_R' = r_{1Q} + r_{1R}'$. Hence $N \le \ncrk(\mathcal{N}_{\mathrm{BIG}}) \le a + \ncrk(\widetilde{\mathcal{N}}) = (r - s_Q - r_{1Q} - s_R' - r_{1R}') + r_{1Q} + r_{1R}' = r - s_Q - s_R'$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:syzygy-families}]
Write $r = 5 t + 2 e$ and $N = 3 t + e$ with $t \ge 1$ and $e \in \{1, 2\}$. Pass to $L_{\overline{F}}$ via~\cite[Lemma~2.1]{Tom26c}. By Theorem~\ref{thm:alpha4-below-8-5}(1), $\ncrk(L_{\overline{F}}) \le \lfloor \frac{8}{5} r \rfloor = r + N$, so ruling out $\ncrk(L_{\overline{F}}) = r + N$ proves $M_{F, 4}(r) \le r + N - 1$. Suppose for contradiction that $\dim_{\overline{F}}(L_{\overline{F}}) \le 4$, $\crk(L_{\overline{F}}) = r$, and $\ncrk(L_{\overline{F}}) = r + N$. Since $N > \frac{1}{2} r$, Lemmas~\ref{lem:krylov} and~\ref{lem:second-stage} apply (with $r_Q, r_R, r_R' \ge 1$).

First,~\eqref{eq:5N-side} on both sides gives $15 t + 5 e = 5 N \le 3 r \pm 3(r_Q - r_R) = 15 t + 6 e \pm 3(r_Q - r_R)$, so $3|r_Q - r_R| \le e \le 2$, whence $r_Q = r_R$. Second, Lemma~\ref{lem:krylov}(3) gives $6 t + 2 e = 2 N \le 3(5 t + 2 e - r_Q - (s_Q - r_{1Q}))$, so $3(s_Q - r_{1Q}) \le 9 t + 4 e - 3 r_Q$. Since $\lfloor 4 e / 3 \rfloor = e$ for $e \in \{1, 2\}$, we obtain $s_Q - r_{1Q} \le 3 t + e - r_Q = N - r_Q$. Together with $r_{Q_Q} \ge N - r_Q$ and $r_{1Q} \ge N - r_Q$, this forces $s_Q - r_{1Q} = m_{1Q} + z_{0Q} = r_{Q_Q} = N - r_Q$. By Lemma~\ref{lem:krylov}(2), $N - r_Q = r_{Q_Q} \le m_{1Q}^{(1)} + z_{0Q} \le m_{1Q} + z_{0Q} = N - r_Q$, so every right-singular block of $M_Q^*$ has $\varepsilon_i = 1$ and $r_{1Q} = m_{1Q}^{(1)} \le N - r_Q$; hence $r_{1Q} = N - r_Q$, $z_{0Q} = 0$, and $s_Q = 2(N - r_Q)$. Third, $6 t + 2 e = 2 N \le 3(r - r_Q + k_Q - s_Q) = 3(r_Q - t + k_Q)$ gives $3 k_Q \ge 9 t + 2 e - 3 r_Q$; since $\lceil 2 e / 3 \rceil = e$ for $e \in \{1, 2\}$, we get $k_Q \ge 3 t + e - r_Q = r_{1Q}$, so $k_Q = r_{1Q} = N - r_Q$.

Next turn to $R_{2, \mathrm{bot}}^T$: here $N_{\mathrm{bot}} := N - k_Q = r_Q$ and $r_R' \le r_Q - k_Q = 2 r_Q - N$. By Lemma~\ref{lem:second-stage}(4), $6 t + 2 e = 2 N \le 3(r - r_Q + k_R' - s_R')$, so $3(s_R' - k_R') \le 9 t + 4 e - 3 r_Q$ and $s_R' - k_R' \le N - r_Q$. Conversely, $s_R' - k_R' \ge s_R' - r_{1R}' \ge r_{R_R}' \ge N_{\mathrm{bot}} - r_R' \ge r_Q - (2 r_Q - N) = N - r_Q$. Equality holds throughout: $r_R' = 2 r_Q - N$, $k_R' = r_{1R}'$, and $s_R' - r_{1R}' = m_{1R}' + z_{0R}' = r_{R_R}' = N - r_Q$. Moreover, $r_{1R}' \ge N_{\mathrm{bot}} - r_R' = N - r_Q$ and Lemma~\ref{lem:krylov}(2) ($N - r_Q = r_{R_R}' \le m_{1R}^{(1)'} + z_{0R}' \le m_{1R}' + z_{0R}' = N - r_Q$) force $z_{0R}' = 0$, $k_R' = r_{1R}' = N - r_Q$, and $s_R' = 2(N - r_Q)$.

Because $k_Q = r_{1Q}$ and $k_R' = r_{1R}'$, Proposition~\ref{prop:bilinear-syzygy} yields
\[
  3 t + e = N \le r - s_Q - s_R' = (5 t + 2 e) - 4(3 t + e - r_Q) = 4 r_Q - 7 t - 2 e,
\]
so $4 r_Q \ge 10 t + 3 e$, while $2 r_Q = r_Q + r_R \le r = 5 t + 2 e$. We now inspect the three cases:
\begin{itemize}[leftmargin=2em]
  \item \emph{Case~(1): $e = 1$ ($r = 5 t + 2$, $N = 3 t + 1$, $t \ge 1$).} Here $\frac{5}{2} t + \frac{3}{4} \le r_Q \le \frac{5}{2} t + 1$. If $t$ is odd, $\lfloor \frac{5}{2} t + 1 \rfloor = \frac{5}{2} t + \frac{1}{2} < \frac{5}{2} t + \frac{3}{4}$, a contradiction. If $t = 2 u$ is even ($u \ge 1$), then $r_Q = r_R = 5 u + 1$, $r = 10 u + 2$, $N = 6 u + 1$, $k_Q = r_{1Q} = u$, $s_Q = 2 u$, and~\eqref{eq:mstar-col} gives $d_Q \le 8 u + 3$ (symmetrically $d_R \le 8 u + 3$, so $d_Q + d_R \le 16 u + 6$). On the other hand, summing~\cite[Lemma~2.1(2),(4)]{Tom26d} at $(d_Q, 0)$ and $(0, d_R)$ gives $6 N + 36 r_Q - 4(d_Q + d_R) \le 14 r$, i.e., $4(d_Q + d_R) \ge 76 u + 14$, so $d_Q + d_R \ge 19 u + 4 > 16 u + 6$ for every $u \ge 1$, a contradiction.
  \item \emph{Case~(2): $e = 2$, $t = 2 u$ even ($r = 10 u + 4$, $N = 6 u + 2$, $u \ge 2$).} Here $5 u + \frac{3}{2} \le r_Q \le 5 u + 2$ forces $r_Q = r_R = 5 u + 2$, $k_Q = r_{1Q} = u$, $s_Q = 2 u$. By~\eqref{eq:mstar-col}, $d_Q \le 8 u + 6$, so $d_Q + d_R \le 16 u + 12$, whereas summing~\cite[Lemma~2.1(2),(4)]{Tom26d} at $(d_Q, 0)$ and $(0, d_R)$ gives $4(d_Q + d_R) \ge 76 u + 28$, i.e., $d_Q + d_R \ge 19 u + 7 > 16 u + 12$ for every $u \ge 2$, a contradiction.
  \item \emph{Case~(3): $e = 2$, $t = 2 u + 1$ odd ($r = 10 u + 9$, $N = 6 u + 5$, $u \ge 4$).} Here $5 u + 4 \le r_Q \le 5 u + \frac{9}{2}$ forces $r_Q = r_R = 5 u + 4$, $k_Q = r_{1Q} = u + 1$, $s_Q = 2 u + 2$. By~\eqref{eq:mstar-col}, $d_Q \le 8 u + 11$, so $d_Q + d_R \le 16 u + 22$, whereas summing~\cite[Lemma~2.1(2),(4)]{Tom26d} at $(d_Q, 0)$ and $(0, d_R)$ gives $4(d_Q + d_R) \ge 76 u + 48$, i.e., $d_Q + d_R \ge 19 u + 12 > 16 u + 22$ for every $u \ge 4$, a contradiction. \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:alpha4-below-8-5}(2)]
Over every field $F$, $M_{F, 4}(r) \ge M_{F, 3}(r) = \lfloor \frac{3}{2} r \rfloor$ by~\cite[Theorem~1.4(2)]{Tom26c}. Exactness for $0 \le r \le 8$ holds by~\cite[Theorem~1.1(2)]{Tom26d}. At $r = 10$, Theorem~\ref{thm:alpha4-below-8-5}(1) ($t = 2$) gives $M_{F, 4}(10) \le 15$, hence $M_{F, 4}(10) = 15$. At $r = 12$, Theorem~\ref{thm:syzygy-families}(1) ($t = 2$) gives $M_{F, 4}(12) \le 18$, hence $M_{F, 4}(12) = 18$, while $M(12) \ge 20$ over every field by~\cite[Theorem~1.1(1)--(3)]{Tom26c} via $X(2, 5) \oplus X(2, 5)$.

It remains to prove $M_{F, 4}(9) = 13$. Using~\cite[Lemma~2.1]{Tom26c} to work over $\overline{F}$, suppose for contradiction that $\dim_{\overline{F}}(L_{\overline{F}}) \le 4$, $\crk(L_{\overline{F}}) = 9$, and $\ncrk(L_{\overline{F}}) \ge 14$. By Theorem~\ref{thm:alpha4-below-8-5}(1), $N = 5 > \frac{1}{2} \cdot 9$, so Lemma~\ref{lem:krylov} and~\eqref{eq:5N-side} apply on both sides with $\dim Q = \dim R = 3$ and $r_Q, r_R \ge 4$. From~\eqref{eq:5N-side} on both sides, $25 \le 27 \pm 3(r_Q - r_R)$, so $r_Q = r_R = 4$ (since $2 r_Q \le 9$). Then $5 \le 4 + r_{Q_Q}$ and $r_1^* \ge 1$, while $10 = 2 N \le 3(9 - 4 - (m_1^* + z_0^*))$ gives $m_1^* + z_0^* = r_{Q_Q} = 1$. Since $r_1^* \ge 1$ and $1 = r_{Q_Q} \le m_1^{(1)*} + z_0^*$, we obtain $m_1^* = m_1^{(1)*} = r_1^* = 1$, $z_0^* = 0$, $s^* = 2$, $p_Q^* = 3$, and $q_Q^* = 2$. By~\cite[Lemma~2.1(1),(3)]{Tom26d} at $(d_Q, 0)$ and $(0, d_R)$, $10 \le 3(9 - 4 - 8 + d_Q)$, so $d_Q, d_R \ge 7$.

In the terminal coordinates of Lemma~\ref{lem:krylov}(1) ($S_1$ of size $3$, $S_2$ of size $6$), $L_1(x, y) Q_Q^* \equiv 0$ confines every column of $Q_Q^*$ to the $1$-dimensional span of $(-y, x)^T$, so column operations on $\mathrm{cols}(Q_Q)$ reduce $Q_Q^*$ to one nonzero column and zero all columns of $Q$ beyond the first $5$. Then $Q_{12}$ has size $3 \times 3$ with $\crk(Q_{12}) = 2$ and $\ncrk(Q_{12}) \ge 5 - 2 = 3$, so $Q_{12}$ is full $\Alt_3$. Conjugating $S_1$ by $\GL_3(\overline{F})$ and reordering columns of $Q$ (admissibly, preserving $S_1 \sqcup S_2$, $Q_{21}$, and $R_2$) places $Q_{12} = \Alt_3(k_1)$ in columns $\{1, 2, 3\}$ of $Q$ (where $k_1 = (k_{1,1}, k_{1,2}, k_{1,3})^T$ has linearly independent entries spanning $\mathrm{span}(t, x, y)$), $Q_{21}$ in columns $\{4, 5\}$ of $Q$, and columns $> 5$ of $Q$ identically zero. Note $\crk(Q_{21}) = 2$, since $\crk(Q_{21}) \le 1$ would give $\ncrk(Q_{21}) \le 1$ and $\ncrk(Q) \le 4 < 5$.

By Lemma~\ref{lem:krylov}(3), $k_t \le 1$, and $k_t = 0$ would give $d_R \le 6 < 7$; hence $k_t = 1$. Left-multiplying $R$ by $W \in \GL_{c - 9}(\overline{F})$ puts $W R = \bigl(\begin{smallmatrix} \gamma k_1^T & \mathbf{r}_{1, S_2} \\ 0 & R_{2, \mathrm{bot}} \end{smallmatrix}\bigr)$ ($\gamma \neq 0$, by~\cite[Lemma~3.2]{Tom26c}), where $R_{2, \mathrm{bot}}$ occupies rows $\{2, \dots, c - 9\}$ and columns $S_2$ ($6$ columns), satisfies $R_{2, \mathrm{bot}} Q_{21} \equiv 0$ inside $\overline{F}^6$, and has $\crk(R_{2, \mathrm{bot}}) \le 4 - 1 = 3$ and $\ncrk(R_{2, \mathrm{bot}}) \ge 5 - 1 = 4$. Thus $\crk(R_{2, \mathrm{bot}}) = 3$, $\ncrk(R_{2, \mathrm{bot}}) = 4$, $\dim R_{2, \mathrm{bot}} = 3$, and $c - 10 \ge 4 > 3$.

Apply Lemma~\ref{lem:krylov}(1)--(2) to the space $Q' := R_{2, \mathrm{bot}}^T \subseteq \Mat_{6 \times (c - 10)}(\overline{F})$, which has $r' := 3$ and $\ncrk(Q') = 4$. Writing $r'_{R_R}$ for the rank of the top-right $2$-dimensional block $Q'_Q$ around a rank-$3$ element of $Q'$, we have $4 = \ncrk(Q') \le 3 + r'_{R_R}$, so $r'_{R_R} \ge 1$. Its terminal pencil $M'^*$ satisfies $r_1'^* \ge 4 - 3 = 1$, $m_1'^* + z_0'^* = s'^* - r_1'^* \ge r'_{R_R} \ge 1$, and $r_1'^* + m_1'^* + z_0'^* = s'^* \le 3$. Since $r_1'^* \ge m_1'^*$ and $1 \le r'_{R_R} \le m_1^{(1)'*} + z_0'^*$ forbids $(m_1'^*, r_1'^*, z_0'^*) = (1, 2, 0)$, only two cases remain:

\begin{itemize}[leftmargin=2em]
  \item \emph{Subcase I: $(m_1'^*, r_1'^*, z_0'^*) = (1, 1, 1)$ ($s'^* = 3, p'^* = 4, q'^* = 0$).} Here $R_{2, \mathrm{bot}}$ vanishes outside a $4$-dimensional coordinate block $C_4 \subseteq S_2$; split $S_2 = C_4 \sqcup \{8, 9\}$. Since $\crk(R_{2, \mathrm{bot}}|_{C_4}) = 3$, $\ker_{\overline{F}(t, x, y)}(R_{2, \mathrm{bot}}|_{C_4})$ is $1$-dimensional, generated by a primitive homogeneous polynomial vector $\mathbf{k}_0 \in \overline{F}[t, x, y]_{d_0}^4$ (the $\gcd$-reduced vector of signed $3 \times 3$ minors of $3$ independent rows of $R_{2, \mathrm{bot}}|_{C_4}$). Because $R_{2, \mathrm{bot}}|_{C_4} Q_{21}|_{C_4} \equiv 0$ and $Q_{21}|_{C_4} \not\equiv 0$ (otherwise $Q_{21}$ lives solely on $\{8, 9\}$, so $d_Q \le 3 + 2 = 5 < 7$), we have $d_0 \in \{0, 1\}$. If $d_0 = 0$, then a constant right-kernel vector gives a $(0, 3)$-compression of $R_{2, \mathrm{bot}}$ of size $3 < 4$, a contradiction. Thus $d_0 = 1$, and every column of $Q_{21}|_{C_4}$ is an $\overline{F}$-scalar multiple of $\mathbf{k}_0$.

  Moreover, $\dim_{\overline{F}} \mathrm{span}\{\text{entries of } \mathbf{k}_0\} = 3$: if this dimension were $1$, conjugating $C_4$ would put $\mathbf{k}_0 = (\ell, 0, 0, 0)^T$ and zero column $1$ of $R_{2, \mathrm{bot}}|_{C_4}$ ($\ncrk \le 3$); if it were $2$, conjugating $C_4$ would put $\mathbf{k}_0 = (x', y', 0, 0)^T$ ($x', y'$ linearly independent), forcing every row of $R_{2, \mathrm{bot}}|_{C_4}$ on its first $2$ columns to be an $\overline{F}$-scalar multiple of $(-y', x')$ and giving a $(1, 2)$-compression of $R_{2, \mathrm{bot}}$ of size $3 < 4$. Since $\mathbf{k}_0$ has $4$ entries in the $3$-dimensional space $\mathrm{span}(k_1)$, conjugating $C_4 = B_3 \sqcup \{7\}$ ($B_3 = \{4, 5, 6\}$) puts $\mathbf{k}_0 = (k_1^T, 0)^T$.

  From $R_{2, \mathrm{bot}}|_{B_3} k_1 \equiv 0$, write any row $\mathbf{r}$ of $R_{2, \mathrm{bot}}|_{B_3}$ as $\mathbf{r} = k_1^T A$ ($A \in \Mat_{3 \times 3}(\overline{F})$); then $a_{ii} = 0$ and $a_{ji} = -a_{ij}$ (in any characteristic), so every row of $R_{2, \mathrm{bot}}|_{B_3}$ lies in the $3$-dimensional row-span of $\Alt_3(k_1)$. Since covering column $7$ leaves $\ncrk(R_{2, \mathrm{bot}}|_{B_3}) \ge 4 - 1 = 3$, these rows span all $3$ rows of $\Alt_3(k_1)$. Row operations on rows $\{2, \dots, c - 9\}$ of $W R$ put rows $\{2, 3, 4\}$ equal to $(0 \mid \Alt_3(k_1) \mid \mathbf{c}_7 \mid 0)$ and rows $\{5, \dots, c - 9\}$ equal to $(0 \mid 0 \mid \mathbf{d}_7 \mid 0)$ on $S_1 \sqcup B_3 \sqcup \{7\} \sqcup \{8, 9\}$, where $\mathbf{d}_7 \not\equiv 0$ (otherwise $R_{2, \mathrm{bot}}$ has at most $3$ nonzero rows, contradicting $\ncrk = 4$). Column operations on columns $\{4, 5\}$ of $Q$ put column $5$ of $Q$ to $0$ on $B_3 \sqcup \{7\}$ and column $4$ of $Q$ to $(k_1^T, 0, *, *)^T$ on $B_3 \sqcup \{7\} \sqcup \{8, 9\}$.

  Pick a nonzero row of $\mathbf{d}_7$ (say row $5$ of $W R$, with entry $\ell \not\equiv 0$ in column $7$). On row $5$ of $W R$ and columns $\{1, 2, 3\}$ of $Q$, the identity $(W R) P Q \equiv 0$ yields $\ell P_{7, S_1} \Alt_3(k_1) \equiv 0$, so $P_{7, S_1} \Alt_3(k_1) \equiv 0$ and $P_{7, S_1} = a_7 k_1^T$ ($a_7 \in \overline{F}$) by~\cite[Lemma~3.2]{Tom26c}. On rows $\{2, 3, 4\}$ of $W R$ and columns $\{1, 2, 3\}$ of $Q$, we get $\Alt_3(k_1) P_{B_3, S_1} \Alt_3(k_1) + \mathbf{c}_7 P_{7, S_1} \Alt_3(k_1) \equiv 0$, which reduces to $\Alt_3(k_1) P_{B_3, S_1} \Alt_3(k_1) \equiv 0$; since $B_3 \cap S_1 = \emptyset$, $P_{B_3, S_1}(A) = 0$ and the proof of~\cite[Theorem~1.4(4)]{Tom26c} gives $P_{B_3, S_1} = \mathbf{a}' k_1^T + k_1 \mathbf{w}^T$. Subtract $\mathbf{w}^T$ times column $4$ of $Q$ (zero on row $7$ and rows $\{10, \dots, c\}$) from columns $S_1$, and then subtract $\gamma^{-1}\mathbf{a}'$ and $\gamma^{-1} a_7$ times row $1$ of $W R$ (zero on columns $\{10, \dots, b\}$) from rows $B_3$ and row $7$; this zeroes the entire $4 \times 3$ block $P_{B_3 \cup \{7\}, S_1}$ while keeping rows $\{2, \dots, c - 9\}$ of $W R$ zero on $S_1 \sqcup Q$ and column $5$ of $Q$ zero on $B_3 \sqcup \{7\}$. Rows $S_1 \sqcup \{8, 9\}$ together with row $1$ of $W R$ ($6$ rows), and columns $S_2$ together with column $4$ of $Q$ ($7$ columns), then form a $(6, 7)$-compression of $L_{\overline{F}}$ of size $13 < 14$, a contradiction.

  \item \emph{Subcase II: $(m_1'^*, r_1'^*, z_0'^*) = (1, 1, 0)$ ($s'^* = 2, p'^* = 3, q'^* = 1$).} Here $R_{2, \mathrm{bot}}$ is block upper-triangular on a split $S_2 = B_2 \sqcup B_3$ ($B_2 = \{4, 5, 6\}$, $B_3 = \{7, 8, 9\}$). Since $z_0'^* = 0$, $M'^* = L_1$ reduces $Q'^*_Q$ to one nonzero column, so after row operations on $\{2, \dots, c - 9\}$ of $W R$ and $\GL_3$-alignment on $B_3$ (as in the proof of~\cite[Theorem~1.4(4)]{Tom26c}), rows $\{6, \dots, c - 9\}$ of $W R$ vanish identically, row $2$ of $W R$ equals $(0_{1 \times 3} \mid \mathbf{r}_{\mathrm{top}} \mid \mathbf{u}^T)$ on $S_1 \sqcup B_2 \sqcup B_3$ with $\mathbf{r}_{\mathrm{top}} \not\equiv 0$ (since $\ncrk(R_{2, \mathrm{bot}}) = 4$), and rows $\{3, 4, 5\}$ of $W R$ equal $(0 \mid 0 \mid \Alt_3(k_1))$.

  From $R_{2, \mathrm{bot}} Q_{21} \equiv 0$ on rows $\{3, 4, 5\}$ and~\cite[Lemma~3.2]{Tom26c}, $Q_{21}$ on $B_3$ consists of scalar multiples of $k_1$. Column operations on columns $\{4, 5\}$ of $Q$ put column $5$ into $(\mathbf{q}_{S_1, 5}^T, \mathbf{v}_5^T, 0, 0, 0)^T$ on $S_1 \sqcup B_2 \sqcup B_3$ with $\mathbf{v}_5 \not\equiv 0$ (since $\crk(Q_{21}) = 2$), and row $2$ of $W R$ times column $5$ of $Q$ gives $\mathbf{r}_{\mathrm{top}} \mathbf{v}_5 \equiv 0$. Column $4$ of $Q$ cannot vanish on $B_3$, since otherwise $Q_{21}$ lives solely in $B_2$ and $d_Q \le 6 < 7$. Rescaling puts column $4$ of $Q$ into $(\mathbf{q}_{S_1, 4}^T, \mathbf{q}_{B_2, 4}^T, k_1^T)^T$, and $W R \cdot Q \equiv 0$ gives $\mathbf{r}_{\mathrm{top}} \mathbf{q}_{B_2, 4} + \mathbf{u}^T k_1 \equiv 0$ and $\gamma k_1^T \mathbf{q}_{S_1, 5} + \mathbf{r}_{1, B_2} \mathbf{v}_5 \equiv 0$.

  On rows $\{3, 4, 5\}$ of $W R$ and columns $\{1, 2, 3\}$ of $Q$, the relation $(W R) P Q \equiv 0$ gives $\Alt_3(k_1) P_{B_3, S_1} \Alt_3(k_1) \equiv 0$, so $P_{B_3, S_1} = \mathbf{a}' k_1^T + k_1 \mathbf{w}^T$ by the proof of~\cite[Theorem~1.4(4)]{Tom26c}. Subtract $\mathbf{w}^T$ times column $4$ of $Q$ from columns $S_1$ and $\gamma^{-1}\mathbf{a}'$ times row $1$ of $W R$ from rows $B_3$; this zeroes $P_{B_3, S_1}$ identically and replaces $P_{B_2, S_1}, P_{B_3, B_2}$ by $\widetilde{P}_{B_2, S_1} := P_{B_2, S_1} - \mathbf{q}_{B_2, 4} \mathbf{w}^T$ and $\widetilde{P}_{B_3, B_2} := P_{B_3, B_2} - \gamma^{-1} \mathbf{a}' \mathbf{r}_{1, B_2}$. Write $\widetilde{P}_{B_3, B_2} = (\tilde{\mathbf{p}}_4 \mid \tilde{\mathbf{p}}_5 \mid \tilde{\mathbf{p}}_6)$ for its columns indexed by $B_2 = \{4, 5, 6\}$. On row $2$ of $W R$ with columns $\{1, 2, 3\}$ of $Q$, and on rows $\{3, 4, 5\}$ of $W R$ with column $5$ of $Q$, the identity $(W R) P Q \equiv 0$ together with $\mathbf{u}^T k_1 = -\mathbf{r}_{\mathrm{top}} \mathbf{q}_{B_2, 4}$ and $\gamma k_1^T \mathbf{q}_{S_1, 5} = -\mathbf{r}_{1, B_2} \mathbf{v}_5$ yields
  \[
    \mathbf{r}_{\mathrm{top}}\, \widetilde{P}_{B_2, S_1}\, \Alt_3(k_1) \equiv 0, \qquad
    \Alt_3(k_1)\, \widetilde{P}_{B_3, B_2}\, \mathbf{v}_5 \equiv 0.
  \]
  Observe that for any homogeneous degree-$d$ vector $\mathbf{q}$ in $\overline{F}[k_{1,1}, k_{1,2}, k_{1,3}]_d^3$ ($d \ge 1$) satisfying $\Alt_3(k_1) \mathbf{q} \equiv 0$, the same UFD divisibility as in~\cite[Lemma~3.2]{Tom26c} yields $k_{1,i} \mid q_i$ for each $i$ and hence $\mathbf{q} = g \cdot k_1$ for a homogeneous polynomial $g$ of degree $d - 1$.

  Put $d_v := \dim_{\overline{F}} \mathrm{span}\{\text{entries of } \mathbf{v}_5\} \in \{1, 2, 3\}$ and $d_r := \dim_{\overline{F}} \mathrm{span}\{\text{entries of } \mathbf{r}_{\mathrm{top}}\} \in \{1, 2, 3\}$. From $\mathbf{r}_{\mathrm{top}} \mathbf{v}_5 \equiv 0$, we cannot have $d_v = d_r = 3$: if $d_r = 3$, write $\mathbf{v}_5 = A \mathbf{r}_{\mathrm{top}}^T$; then $\mathbf{r}_{\mathrm{top}} A \mathbf{r}_{\mathrm{top}}^T \equiv 0$ forces $a_{ii} = 0$ and $a_{ji} = -a_{ij}$, so $\mathbf{v}_5 = \Alt_3(\mathbf{r}_{\mathrm{top}}) c$ ($c \in \overline{F}^3 \setminus \{0\}$), whence $c^T \mathbf{v}_5 \equiv 0$ and $d_v \le 2$. Nor can we have $(d_v, d_r) \in \{(1, 3), (3, 1)\}$: if $d_v = 1$, then $\mathbf{v}_5 = \ell c$ ($\ell \not\equiv 0$, $c \in \overline{F}^3 \setminus \{0\}$), so $\mathbf{r}_{\mathrm{top}} c \equiv 0$ and $d_r \le 2$; symmetrically $d_r = 1$ implies $d_v \le 2$. Three branches remain:
  \begin{itemize}[leftmargin=1.5em]
    \item \emph{Branch IIa ($d_v = 2$).} Conjugate $B_2$ so $\mathbf{v}_5 = (0, -y', x')^T$ ($x', y'$ linearly independent); then $\mathbf{r}_{\mathrm{top}} = (r_4, \lambda x', \lambda y')$ ($\lambda \in \overline{F}$). If $\lambda = 0$, then $r_4 \not\equiv 0$ and $r_4 \widetilde{P}_{4, S_1} \Alt_3(k_1) \equiv 0$ gives $\widetilde{P}_{4, S_1} = a_4 k_1^T$, cleared by row $1$ of $W R$; rows $S_1 \sqcup \{5, 6\}$ plus row $1$ of $W R$ ($6$ rows) and columns $S_2$ plus column $4$ of $Q$ ($7$ columns) form a $(6, 7)$-compression of size $13 < 14$. If $\lambda \neq 0$, rescale row $2$ of $W R$ so $\mathbf{r}_{\mathrm{top}} = (r_4, x', y')$. From $\Alt_3(k_1) \widetilde{P}_{B_3, B_2} \mathbf{v}_5 \equiv 0$, the observation above, applied with $d = 2$, gives $-y' \tilde{\mathbf{p}}_5 + x' \tilde{\mathbf{p}}_6 = g(t, x, y)\, k_1$ for a linear form $g$. Extend $(x', y')$ to a basis $(x', y', z')$; setting $x' = y' = 0$ forces the $z'$-coefficient of $g$ to vanish, so $g = -b_5 y' + b_6 x'$ ($b_5, b_6 \in \overline{F}$). UFD divisibility in $\overline{F}[t, x, y]$ yields $\tilde{\mathbf{p}}_5 = b_5 k_1 + x' \mathbf{c}$ and $\tilde{\mathbf{p}}_6 = b_6 k_1 + y' \mathbf{c}$ for some constant $\mathbf{c} \in \overline{F}^3$. Subtract $b_5, b_6$ times column $4$ of $Q$ from columns $\{5, 6\}$ and $\mathbf{c}$ times row $2$ of $W R$ from rows $B_3$ to zero columns $\{5, 6\}$ of $\widetilde{P}_{B_3, B_2}$. Rows $S_1 \sqcup B_2$ plus rows $\{1, 2\}$ of $W R$ ($8$ rows) and columns $B_3 \sqcup \{4\}$ plus column $4$ of $Q$ ($5$ columns) then form an $(8, 5)$-compression of size $13 < 14$.
    \item \emph{Branch IIb ($d_r = 2$).} Symmetrically, conjugate $B_2$ to put $\mathbf{r}_{\mathrm{top}} = (0, x', y')$; then $\mathbf{v}_5 = (v_4, -\mu y', \mu x')^T$ for some $\mu \in \overline{F}$. If $\mu = 0$, then $v_4 \not\equiv 0$ and $\tilde{\mathbf{p}}_4 = b_4 k_1$, cleared by column $4$ of $Q$; rows $S_1 \sqcup B_2$ plus row $1$ of $W R$ ($7$ rows) and columns $B_3 \sqcup \{5, 6\}$ plus column $4$ of $Q$ ($6$ columns) form a $(7, 6)$-compression of size $13 < 14$. If $\mu \neq 0$, rescale column $5$ of $Q$ so $\mathbf{v}_5 = (v_4, -y', x')^T$. From $\mathbf{r}_{\mathrm{top}} \widetilde{P}_{B_2, S_1} \Alt_3(k_1) \equiv 0$, we obtain $x' \widetilde{P}_{5, S_1} + y' \widetilde{P}_{6, S_1} = f(t, x, y)\, k_1^T$; hence $f = a_5 x' + a_6 y'$, $\widetilde{P}_{5, S_1} = a_5 k_1^T + y' c^T$, and $\widetilde{P}_{6, S_1} = a_6 k_1^T - x' c^T$ for some constant row vector $c^T \in (\overline{F}^3)^\vee$. Subtract $\gamma^{-1} a_5, \gamma^{-1} a_6$ times row $1$ of $W R$ from rows $\{5, 6\}$ and add $c^T$ times column $5$ of $Q$ to columns $S_1$ to zero rows $\{5, 6\}$ of $\widetilde{P}_{B_2, S_1}$. Rows $S_1 \sqcup \{4\}$ plus row $1$ of $W R$ ($5$ rows) and columns $S_2$ plus columns $\{4, 5\}$ of $Q$ ($8$ columns) then form a $(5, 8)$-compression of size $13 < 14$.
    \item \emph{Branch IIc ($d_v = d_r = 1$).} Conjugate $B_2$ so $\mathbf{r}_{\mathrm{top}} = (r_4, 0, 0)$ and $\mathbf{v}_5 = (0, 0, v_6)^T$ ($r_4, v_6 \not\equiv 0$). Then $\widetilde{P}_{4, S_1} = a_4 k_1^T$, cleared by row $1$ of $W R$; rows $S_1 \sqcup \{5, 6\}$ plus row $1$ of $W R$ ($6$ rows) and columns $S_2$ plus column $4$ of $Q$ ($7$ columns) form a $(6, 7)$-compression of size $13 < 14$.
  \end{itemize}
\end{itemize}
Every branch reaches a contradiction, so $M_{F, 4}(9) = 13$.
\end{proof}

\begin{table}[htbp]
\centering
\small
\caption{Values and upper bounds for $M_{F, 4}(r)$ ($\dim_F L \le 4$) compared with $\lfloor \frac{3}{2} r \rfloor$, $\lfloor \frac{259}{162} r \rfloor$ (Theorem~\ref{thm:alpha4-below-8-5}(1)), and $\lfloor \frac{8}{5} r \rfloor$ for selected ranks $0 \le r \le 25$. Entries marked $^*$ are sharpened below $\lfloor \frac{259}{162} r \rfloor$ by Theorem~\ref{thm:syzygy-families}.}\label{tab:small-m4}
\smallskip
\begin{tabular}{@{}rcccc@{}}
\toprule
$r$ & $\lfloor \frac{3}{2} r \rfloor$ & $M_{F, 4}(r)$ & $\lfloor \frac{259}{162} r \rfloor$ & $\lfloor \frac{8}{5} r \rfloor$ \\
\midrule
$0..5$ & $0,1,3,4,6,7$ & $0,1,3,4,6,7$ & $0,1,3,4,6,7$ & $0,1,3,4,6,8$ \\
$6$  & $9$  & $9$  & $9$  & $9$  \\
$7$  & $10$ & $10$ & $11$ & $11$ \\
$8$  & $12$ & $12$ & $12$ & $12$ \\
$9$  & $13$ & $13$ & $14$ & $14$ \\
$10$ & $15$ & $15$ & $15$ & $16$ \\
$11$ & $16$ & $\in [16, 17]$ & $17$ & $17$ \\
$12$ & $18$ & $18^*$ & $19$ & $19$ \\
$13$ & $19$ & $\in [19, 20]$ & $20$ & $20$ \\
$14$ & $21$ & $\in [21, 22]$ & $22$ & $22$ \\
$15$ & $22$ & $\in [22, 23]$ & $23$ & $24$ \\
$17$ & $25$ & $\in [25, 26]^*$ & $27$ & $27$ \\
$20$ & $30$ & $\in [30, 31]$ & $31$ & $32$ \\
$22$ & $33$ & $\in [33, 34]^*$ & $35$ & $35$ \\
$24$ & $36$ & $\in [36, 37]^*$ & $38$ & $38$ \\
$25$ & $37$ & $\in [37, 39]$ & $39$ & $40$ \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{The \texorpdfstring{$4$}{4}-Dimensional Column-Span Theorem and Dimension-Five Bounds}\label{sec:span-dim5}

This section contains the proofs of Theorem~\ref{thm:4d-span}(2) and Theorem~\ref{thm:alpha5}.

\begin{proof}[Proof of Theorem~\ref{thm:4d-span}(2)]
The bound for $d^{\mathrm{row}}(L)$ follows by applying the $d^{\mathrm{col}}$ bound to $L^T$. Let $L \subseteq \Mat_{c \times b}(\overline{F})$ satisfy $\dim_{\overline{F}}(L) \le 4$, $r = \crk(L) \ge 1$, and $N = \ncrk(L) - r > \frac{1}{2} r$. Decompose $L$ around $A = \diag(I_r, 0)$ as $B = \bigl(\begin{smallmatrix} P & Q \\ R & 0 \end{smallmatrix}\bigr)$. Since $N > \frac{1}{2} r$, we have $N \ge 1$, $b, c > r$, $\dim_{\overline{F}}(L) = 4$, and $\dim_{\overline{F}} Q(L) = \dim_{\overline{F}} R(L) = 3$ by~\cite[Theorem~1.4(2)]{Tom26c} and Theorem~\ref{thm:4d-span}(1), and the remaining hypotheses of Lemmas~\ref{lem:krylov} and~\ref{lem:second-stage} hold as in the proof of Theorem~\ref{thm:alpha4-below-8-5}(1).

Observe that $d^{\mathrm{col}}(L) = r + d^{\mathrm{col}}(R)$: if $(u^T, v^T) \in (\overline{F}^r)^\vee \oplus (\overline{F}^{c - r})^\vee$ annihilates every matrix in $L$, evaluating at $A = \diag(I_r, 0)$ gives $u = 0$ and then $v^T R(B) \equiv 0$, so the constant left kernel of $L$ equals $\{0\} \oplus \ker_{\mathrm{const}}(R^T)$, whose codimension is $r + d^{\mathrm{col}}(R)$.

We also note the one-stage bound on $d^{\mathrm{col}}(R)$ from Lemma~\ref{lem:krylov}(3): in $W R = \bigl(\begin{smallmatrix} R_{1, \mathrm{top}} & R_{2, \mathrm{top}} \\ 0 & R_{2, \mathrm{bot}} \end{smallmatrix}\bigr)$, the block $R_{2, \mathrm{bot}}$ has dimension at most $3$, $\crk(R_{2, \mathrm{bot}}) \le r_R - k_Q$, and $\ncrk(R_{2, \mathrm{bot}}) \ge \ncrk(R) - k_Q \ge N - k_Q$, so~\cite[Theorem~1.4(3)]{Tom26c} yields
\[
  d^{\mathrm{col}}(R) \le k_Q + d^{\mathrm{col}}(R_{2, \mathrm{bot}}) \le k_Q + 3\bigl(2(r_R - k_Q) - (N - k_Q)\bigr) = 6 r_R - 3 N - 2 k_Q.
\]

Now take the following $16$ inequalities, weighted as indicated:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item $d^{\mathrm{col}}(R) - 6 r_R + 3 N + 2 k_Q \le 0$ (above, weight $12$);
  \item $d^{\mathrm{col}}(R) - 4 k_Q - 4 r_R' - 2 s_R' + 3 N \le 0$ (Lemma~\ref{lem:second-stage}(3), weight $582$);
  \item $N - r_Q - r_{Q_Q} \le 0$ (\cite[Lemma~3.1(2) and Theorem~1.4(1)]{Tom26c}, weight $3342$);
  \item $N - r_Q - r_{1Q} \le 0$ (Lemma~\ref{lem:krylov}(2), weight $144$);
  \item $r_{Q_Q} + r_{1Q} - s_Q \le 0$ (Lemma~\ref{lem:krylov}(2), weight $3342$);
  \item $k_Q - r_{1Q} \le 0$ (Lemma~\ref{lem:krylov}(3), weight $2244$);
  \item $3 N + d_Q + 6 r_R + 5 s_Q - r_{1Q} - 5 k_Q \le 6 r$ (equation~\eqref{eq:mstar-col}, weight $552$);
  \item $3 N + d_R + 6 r_R + 12 r_Q - 5 d_Q \le 7 r$ (\cite[Lemma~2.1(2)]{Tom26d} at $(d_Q, 0)$, weight $115$);
  \item $3 N + d_Q + 6 r_Q + 12 r_R - 5 d_R \le 7 r$ (\cite[Lemma~2.1(4)]{Tom26d} at $(0, d_R)$, weight $23$);
  \item $r_R' + k_Q - r_R \le 0$ (Lemma~\ref{lem:krylov}(3), weight $4206$);
  \item $N - k_Q - r_R' - r_{R_R}' \le 0$ ($R_{2, \mathrm{bot}}^T$-side~\cite[Lemma~3.1(2) and Theorem~1.4(1)]{Tom26c}, weight $1386$);
  \item $r_{R_R}' + r_{1R}' - s_R' \le 0$ ($R_{2, \mathrm{bot}}^T$-side Lemma~\ref{lem:krylov}(2), weight $1386$);
  \item $k_R' + s_Q - r_Q \le 0$ (Lemma~\ref{lem:second-stage}(1), weight $180$);
  \item $3 N + k_Q + 6 r_Q + 7 s_R' - 2 r_{1R}' - 3 k_R' - z_{0R}' \le 6 r$ (Lemma~\ref{lem:second-stage}(4), weight $358$);
  \item $N - k_Q - r_R' - s_R' + z_{0R}' + k_R' \le 0$ (Lemma~\ref{lem:second-stage}(2), weight $492$);
  \item $3 N + 3 s_Q + 4 s_R' + k_Q + 3 k_R' - 3 r_{1Q} - 5 r_{1R}' - z_{0R}' \le 3 r$ (Lemma~\ref{lem:second-stage}(5), weight $134$).
\end{enumerate}
The resulting coefficients are:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
  \item $d^{\mathrm{col}}(R)$: $12 + 582 = 594$; \quad $N$: $3(594) + 3342 + 144 + 3(690) + 1386 + 3(358) + 492 + 3(134) = 10692$;
  \item $r_Q$: $-3342 - 144 + 1380 + 138 - 180 + 2148 = 0$; \quad $r_R$: $-72 + 3312 + 690 + 276 - 4206 = 0$;
  \item $d_Q$: $552 - 575 + 23 = 0$; \quad $d_R$: $115 - 115 = 0$;
  \item $r_{Q_Q}$: $-3342 + 3342 = 0$; \quad $r_{R_R}'$: $-1386 + 1386 = 0$;
  \item $s_Q$: $-3342 + 2760 + 180 + 402 = 0$; \quad $s_R'$: $-1164 - 1386 + 2506 - 492 + 536 = 0$;
  \item $r_{1Q}$: $-144 + 3342 - 2244 - 552 - 402 = 0$; \quad $r_{1R}'$: $1386 - 716 - 670 = 0$;
  \item $k_Q$: $24 - 2328 + 2244 - 2760 + 4206 - 1386 + 358 - 492 + 134 = 0$;
  \item $k_R'$: $180 - 1074 + 492 + 402 = 0$; \quad $r_R'$: $-2328 + 4206 - 1386 - 492 = 0$; \quad $z_{0R}'$: $-358 + 492 - 134 = 0$;
  \item right-hand side: $(3312 + 805 + 161 + 2148 + 402)\, r = 6828\, r$.
\end{itemize}
Therefore $594\, d^{\mathrm{col}}(R) + 10692\, N \le 6828\, r$. Dividing by $6$ gives $99\, d^{\mathrm{col}}(R) + 1782\, N \le 1138\, r$. Adding $99\, r$ to both sides and substituting $d^{\mathrm{col}}(L) = r + d^{\mathrm{col}}(R)$ yields $99\, d^{\mathrm{col}}(L) + 1782\, N \le 1237\, r$. At $N = \frac{97}{162}\, r$, $1782 \cdot \frac{97}{162} = 1067$, so $99\, d^{\mathrm{col}}(L) \le 170\, r$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:alpha5}]
(1) Let $L \subseteq \Mat_{c \times b}(F)$ satisfy $\dim_F(L) \le 5$ and $r := \crk(L) \ge 0$. If $r = 0$, then $L = \{0\}$. Assume $r \ge 1$. Working over $\overline{F}$ via~\cite[Lemma~2.1]{Tom26c}, write $N := \ncrk(L_{\overline{F}}) - r$. If $N \le \frac{97}{162} r$ (which holds in particular if $b \le r$, $c \le r$, or $\dim_{\overline{F}}(L_{\overline{F}}) \le 4$ by Theorem~\ref{thm:alpha4-below-8-5}(1)), then $N < \frac{2821}{3564} r$ and we are done. Assume therefore that $N > \frac{97}{162} r$, so $N \ge 1$, $b, c > r$, and $\dim_{\overline{F}}(L_{\overline{F}}) = 5$. Decompose $L_{\overline{F}}$ around $A = \diag(I_r, 0)$ as $B = \bigl(\begin{smallmatrix} P & Q \\ R & 0 \end{smallmatrix}\bigr)$, so $\dim Q, \dim R \le 4$, $r_Q + r_R \le r$, and $\ncrk(Q), \ncrk(R) \ge N$. Set $N_Q := \ncrk(Q) - r_Q \ge N - r_Q$ and $N_R := \ncrk(R) - r_R \ge N - r_R$.

If $N_Q \le \frac{1}{2} r_Q$, then $N \le \frac{3}{2} r_Q$, while Theorem~\ref{thm:alpha4-below-8-5}(1) gives $N \le \frac{259}{162} r_R$; hence $\frac{1004}{777} N = (\frac{2}{3} + \frac{162}{259}) N \le r_Q + r_R \le r$, so $N \le \frac{777}{1004} r < \frac{2821}{3564} r$ (since $777 \cdot 3564 = 2769228 < 2832284 = 1004 \cdot 2821$). The case $N_R \le \frac{1}{2} r_R$ is symmetric.

Assume now that $N_Q > \frac{1}{2} r_Q$ and $N_R > \frac{1}{2} r_R$. In particular $r_Q, r_R \ge 1$, and Theorem~\ref{thm:4d-span}(2) applied to $Q$ and $R^T$ gives
\[
  99\, d_Q + 1782\, N \le 3019\, r_Q \quad (S_Q), \qquad 99\, d_R + 1782\, N \le 3019\, r_R \quad (S_R).
\]
At $(d_Q, 0)$, Lemma~\ref{lem:m-comp-gen} yields a residual matrix $\mathcal{M}_Q$ with $\dim \mathcal{M}_Q \le 4$, $\ncrk(\mathcal{M}_Q) \ge N \ge 1$, $d^{\mathrm{row}}(\mathcal{M}_Q) \ge d_R + d_Q - r$, and $c_Q := \crk(\mathcal{M}_Q) \le r - r_R - 2 r_Q + d_Q$ (with $c_Q \ge 1$ since $\ncrk(\mathcal{M}_Q) \ge 1$). In Branch $A_Q$, we have $\ncrk(\mathcal{M}_Q) \le \frac{3}{2} c_Q$, giving
\[
  2 N + 3 r_R + 6 r_Q - 3 d_Q \le 3 r \quad (M_{Q, A}).
\]
In Branch $B_Q$, we have $\ncrk(\mathcal{M}_Q) > \frac{3}{2} c_Q$, so Theorem~\ref{thm:4d-span}(2) applies to $\mathcal{M}_Q^T$ and gives $99(d_R + d_Q - r) + 1782(N - c_Q) \le 1237 c_Q$, i.e., $99(d_R + d_Q - r) + 1782 N \le 3019 c_Q \le 3019(r - r_R - 2 r_Q + d_Q)$, which rearranges to
\[
  1782 N + 99 d_R - 2920 d_Q + 3019 r_R + 6038 r_Q \le 3118 r \quad (M_{Q, B}).
\]
Symmetrically at $(0, d_R)$, the residual matrix $\mathcal{M}_R$ satisfies either Branch $A_R$ ($M_{R, A}$: $2 N + 3 r_Q + 6 r_R - 3 d_R \le 3 r$) or Branch $B_R$ ($M_{R, B}$: $1782 N + 99 d_Q - 2920 d_R + 3019 r_Q + 6038 r_R \le 3118 r$). Up to exchanging $Q$ and $R$, three branch pairs arise:
\begin{itemize}[leftmargin=2em]
  \item \emph{Branch $(A_Q, A_R)$.} Summing $33(M_{Q, A} + M_{R, A}) + (S_Q + S_R) + 2722(r_Q + r_R \le r)$ cancels $d_Q, d_R, r_Q, r_R$ and gives $3696 N \le 2920 r$, i.e., $462 N \le 365 r$, so $r + N \le \frac{827}{462} r < \frac{6385}{3564} r$.
  \item \emph{Branch $(A_Q, B_R)$.} Summing $99627\, M_{Q, A} + 99\, M_{R, B} + 2920(S_Q + S_R) + 7918837(r_Q + r_R \le r)$ eliminates $d_Q, d_R, r_Q, r_R$ (on $d_Q$: $-298881 + 9801 + 289080 = 0$; on $d_R$: $-289080 + 289080 = 0$; on $r_Q, r_R$: $3019(297 - 2920) + 7918837 = 0$) and gives $10782552 N \le 8526400 r$. Dividing by $8$ gives $1347819 N \le 1065800 r$, so $r + N \le \frac{2413619}{1347819} r < \frac{6385}{3564} r$.
  \item \emph{Branch $(B_Q, B_R)$.} Summing $99(M_{Q, B} + M_{R, B}) + 2821(S_Q + S_R) + 7619956(r_Q + r_R \le r)$ eliminates $d_Q, d_R, r_Q, r_R$ (on $d_Q, d_R$: $99(-2821) + 2821(99) = 0$; on $r_Q, r_R$: $896643 - 8516599 + 7619956 = 0$) and gives $10406880 N \le 8237320 r$. Dividing by $2920$ gives $3564 N \le 2821 r$, so $r + N \le \frac{6385}{3564} r$.
\end{itemize}
In every case, $\ncrk_F(L) \le \frac{6385}{3564} r = \bigl(2 - \frac{743}{3564}\bigr) r$. For $m \ge 6$,~\cite[Lemma~2.1]{Tom26c} gives $\alpha_F(m) \le \alpha_{\overline{F}}(m)$ and~\cite[Lemma~3.1(2)]{Tom26c} gives $\alpha_{\overline{F}}(m) \le 1 + \frac{1}{2}\alpha_{\overline{F}}(m - 1)$; induction from $m = 5$ proves $\alpha_F(m) \le 2 - \frac{743}{3564 \cdot 2^{m - 5}}$, and the lower bound $2 - 1/\lceil m/2 \rceil$ is~\cite[Theorem~1.4(4)]{Tom26c}.

(2) Direct floor evaluation of $\frac{6385}{3564} r$ at $r = 15, 20, 25, 30$ gives $26, 35, 44, 53$.
\end{proof}

\FloatBarrier
\subsection*{Open questions}
We close with some open questions. Added: questions~(2) and~(4) and the case $r = 11$ of question~(1) are settled in~\cite{Tom26f}, which proves $M(11) = 17$ and $M_{F, 4}(11) = 16$ extends Proposition~\ref{prop:bilinear-syzygy} to excess $1$, and answers question~(2) in the negative for general constant-rank borders at excess $2$.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item Does every $4$-dimensional matrix space satisfy $\ncrk(L) \le \frac{3}{2}\crk(L)$, i.e., $\alpha_F(4) = \frac{3}{2}$? By Theorem~\ref{thm:alpha4-below-8-5}, the first open rank for $4$-dimensional spaces is $r = 11$, where $M_{F, 4}(11) \in \{16, 17\}$.
  \item Can the bilinear syzygy decomposition of Proposition~\ref{prop:bilinear-syzygy} be extended quantitatively to partial kernel ranks $k_Q < r_{1Q}$ and $k_R' < r_{1R}'$? Any bound of the form $\ncrk(\widetilde{\mathcal{N}}) \le k_Q + k_R' + \frac{3}{2}\bigl((r_{1Q} - k_Q) + (r_{1R}' - k_R')\bigr)$ would lower $\alpha_F(4)$ further via the inequalities of Lemma~\ref{lem:second-stage}.
  \item Can $\alpha_F(m)$ be bounded below $2 - c/2^m$ as $m \to \infty$, e.g., approaching the exterior-space lower bound $2 - 1/\lceil m/2 \rceil$? Theorem~\ref{thm:alpha5} raises the constant $c$ at every $m \ge 5$, while obtaining a column-span bound in dimension $5$ with coefficient of $r$ less than $2$ remains open.
  \item What is the exact unconstrained maximum $M(11) \in \{17, 18\}$? By Theorem~\ref{thm:alpha4-below-8-5}(1), any space attaining $\crk = 11, \ncrk = 18$ must have dimension at least $5$.
\end{enumerate}

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\bibliographystyle{amsplain}
{\sloppy
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}
}

\end{document}